\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={Deciding stability in the plane},pdfauthor={Jun Liu},
 pdfkeywords={Lyapunov stability, global asymptotic stability, planar vector
 fields, decidability, return map, arithmetical hierarchy}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\LS}{\mathrm{LS}}
\newcommand{\LAS}{\mathrm{LAS}}
\newcommand{\GAS}{\mathrm{GAS}}
\DeclareMathOperator{\sgn}{sgn}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,leftmargin=2.1em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,leftmargin=1.6em}
\title{Deciding stability in the plane}
\author{Jun Liu}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Suppose a planar vector field has no periodic orbit. Can one
decide whether the origin is globally asymptotically stable?
We give an algorithm for rational polynomial fields of arbitrary
degree. For entire fields given by integer arithmetic and sine
the problem is $\Pi^0_2$-complete, even with a unique hyperbolic
sink and complete flow. Inverting the plane and reversing time
turns escape to infinity into instability at a globally attractive
equilibrium. With global attraction promised, Lyapunov stability
is decidable for analytic germs with effective exact algebraic
Taylor coefficients, but $\Pi^0_2$-complete for smooth fields
belonging simultaneously to every Gevrey class of order greater
than one. Without dynamical promises the two local stability
questions admit eventually correct computable predictions for
analytic inputs. For effective smooth fields Lyapunov stability
is $\Pi^0_3$-complete and local asymptotic stability is
$\Sigma^0_3$-complete. Finally, we show that unrestricted rational
polynomial global asymptotic stability is Turing equivalent to
periodic-orbit existence on a decidable class of planar fields.
\end{abstract}

\section{Two questions about convergence}\label{sec:intro}

Consider an autonomous equation
\[
             \dot z=F(z),\qquad z\in\R^2,\qquad F(0)=0.
\]
Suppose the origin is a hyperbolic sink, there is no other
equilibrium and there are no periodic orbits. Every bounded
forward trajectory converges to zero. Must all trajectories do so?
The answer depends on the field. Can we decide it from a formula
for $F$?

Suppose instead that we know every trajectory converges to zero.
Can we decide whether the origin is Lyapunov stable? A single orbit
that tends to zero in both time directions would disprove stability.
Such an orbit can leave a fixed neighborhood of zero from initial
points arbitrarily close to zero, even though it eventually returns
and converges.

On the line both questions have affirmative answers directly from
the signs of the vector field. A unique sink forces the signs on
the two half-lines when there are no other equilibria. Pointwise
convergence forces the same signs.
Even when the signs are unknown, they give scalar tests for stability
and for several stronger properties \cite{LiuLine,LiuRates}.
In the plane the two questions distinguish three classes of vector
fields.

\subsection{Two changes in decidability}

\Cref{tab:promises} summarizes our first comparison. In the first
row we retain only the absence of periodic orbits. In the second
row we assume pointwise convergence, with no bound on the time
to enter a given neighborhood. Each undecidability result holds
for a fixed formula with one integer parameter. In fact it is
as hard as deciding whether a given program halts on every input.
There is no algorithm that always returns the right answer in
finite time. Even a procedure allowed to change its answer
arbitrarily often cannot always settle on the correct one.

\begin{table}[ht]
\centering
\caption{Two decisions under dynamical promises. LS denotes
Lyapunov stability and GAS global asymptotic stability.
The analytic local test uses exact algebraic Taylor coefficients.}
\label{tab:promises}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Question and promise & Polynomial & Analytic & Smooth\\
\midrule
GAS, no periodic orbit & decidable & $\Pi^0_2$-complete & $\Pi^0_2$-complete\\
LS, all solutions tend to zero & decidable & decidable & $\Pi^0_2$-complete\\
\bottomrule
\end{tabular*}
\end{table}

The same construction explains both changes. In
\cref{thm:escape} one coordinate decreases in magnitude, while
the other can go to infinity along a narrow strip. We place a
strip at each of a sequence of heights. Computation determines
which strips allow escape. This yields an entire field, built
using only integer arithmetic and sine, with a prescribed sink
and no periodic orbits. For one fixed field, basin membership on a
single ray already encodes the halting problem, with a uniform
margin in the initial condition (\cref{thm:basin}).

Inversion takes infinity to zero. After a change of speed and
time reversal, every orbit converges to zero, and each escaping
orbit becomes homoclinic. The resulting field is real analytic
off zero and flat at zero. The same formula belongs to every
Gevrey class of order greater than one (\cref{thm:inversion}).

The positive results also use the relation between zero and
infinity. For an analytic germ we can decide whether a trajectory
approaches the equilibrium in negative time along a limiting
direction. This settles stability under pointwise attraction
(\cref{thm:attractive}). A polynomial field has a second analytic
germ at infinity after a change of speed. Testing both germs and
the direction of motion between them gives the algorithm in the
first row (\cref{thm:polynomial}). In particular no bound on the
degree or on the size of a trapping region is required.

\subsection{Without promises}

We also consider local asymptotic stability (LAS), which requires
stability and convergence from some neighborhood.
\Cref{tab:unrestricted} gives the results without assumptions
on the phase portrait. The distinction between a finite formula
and a program that computes exact Taylor coefficients matters here.
A program can represent a polynomial without giving any way to
determine its degree.

\begin{table}[ht]
\centering
\caption{Results without dynamical promises. A limit procedure
produces computable predictions that eventually stabilize to the
correct answer. The notation $\le_T0'$ states this upper bound,
and $\equiv_T0'$ gives in addition a matching halting lower bound.
A class without a completeness assertion is only an upper bound.}
\label{tab:unrestricted}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Input & LS & LAS & GAS\\
\midrule
Rational polynomial lists & $\le_T0'$ & $\le_T0'$ & $\Pi^0_2$\\
Finite analytic formulas & $\le_T0'$ & $\le_T0'$ & $\Pi^0_2$-complete\\
Entire Taylor programs & $\equiv_T0'$ & $\equiv_T0'$ & $\Pi^0_2$-complete\\
Effective smooth fields & $\Pi^0_3$-complete & $\Sigma^0_3$-complete & $\Pi^0_2$-complete\\
\bottomrule
\end{tabular*}
\end{table}

The order of difficulty reverses. For finite analytic formulas
and entire Taylor programs, global asymptotic stability lies strictly above
both local questions in Turing degree. For smooth inputs both
local questions lie strictly above global asymptotic stability.
The smooth lower bounds use periodic orbits accumulating at zero,
even with unit angular speed, monotone radius and a prescribed
Taylor series (\cref{thm:smooth}). We also show what happens
when there can be only one periodic orbit or when all small
periodic orbits are hyperbolic
(\cref{thm:one-circle,thm:hyperbolic}). Even if a smooth focus
is promised, every limit-computable set reduces to the question
of whether it attracts (\cref{prop:smooth-focus}).

The analytic local analysis separates three cases. We decide
stability at nonisolated equilibria for the finite inputs,
including polynomials of arbitrary degree (\cref{thm:arms}).
At an isolated equilibrium we first test for trajectories with
a limiting direction. Only the case of trajectories turning
around zero remains. Here a return map reduces either local
decision problem to the other (\cref{thm:local}). The limit
procedure uses finiteness of isolated cycles. We distinguish
finiteness for each polynomial field, a uniform bound for each
degree, and the result on analytic passages used for general
analytic germs in \cref{app:passages}. None of these finiteness
inputs is needed for \cref{tab:promises}. The assumption of
exact coefficients matters even under global attraction, as
the degree-five family in \cref{ex:coefficient} shows.

\Cref{sec:discussion} describes the Lean~4 formalization of the
results in \cref{tab:promises,tab:unrestricted}.

\subsection{Related work}

Korda \cite{Korda2026} proved undecidability of stability for
polynomial vector fields in higher dimension. Shevchenko, Liu
and Liu \cite{ShevchenkoLiuLiu2026} obtained undecidability of
GAS for homogeneous polynomial fields. In the plane, homogeneity
permits a reduction to angular data
\cite{Korda2026,LiuHomogeneous}. For general rational polynomial
fields our reduction identifies periodic-orbit existence on a
decidable subclass as the remaining global decision problem.
The topological distinction between global attraction and
stability for planar polynomial fields has been studied by
Esp\'in Buend\'ia and Jim\'enez L\'opez \cite{Espin2018}.

The second part of Hilbert's sixteenth problem asks for the
maximum number and relative positions of limit cycles of planar
polynomial fields of a given degree \cite[p.~465]{Hilbert1902}.
Both aspects enter our local stability test. Each switch between
inward and outward returns at decreasing radii requires a distinct
limit cycle in a nested family (\cref{sec:returns}). For GAS the
remaining question on our decidable subclass is whether the input
field admits even one periodic orbit, including the nonisolated
orbits of a center (\cref{sec:polynomial}).

Computability of individual trajectories, basins and periodic
orbits raises related questions. Gra\c ca and Zhong
\cite{Graca2015} constructed a computable analytic system with
a hyperbolic sink whose basin is noncomputable. Cardona, Miranda
and Peralta-Salas \cite[Theorem~10 and Corollary~23]{Cardona2023}
constructed planar gradient fields capable of universal computation,
including an entire example by approximation. Our basin example
uses a finite sine expression and a fixed target disk in the
plane. Gra\c ca and Zhong \cite{GracaZhong2022} studied exact
counts of periodic orbits from computable data, including
positive results for structurally stable flows on the disk.
In \cref{sec:cycles} the fields are defined on the whole plane.
Even with each forward orbit bounded, one may have no computable
bound on where to look for the first periodic orbit.

\section{Inputs and finite-time tests}\label{sec:tests}

We first separate the cost of computing finite pieces of trajectories
from the quantifiers needed to decide stability. Write $B_r$ for the
open Euclidean ball of radius $r$ about zero, $\overline B_r$ for its
closure, and $J(x,y)=(-y,x)$.

\subsection{Stability and attraction}

Let $F$ be a locally Lipschitz field on $\R^2$ with $F(0)=0$.
Write $\Phi_t(z)$ for the maximal solution of $\dot z=F(z)$ with
initial value $z$. The origin is \emph{Lyapunov stable} (LS) if, for
each $\varepsilon>0$, there exists $\delta>0$ such that
$\Phi_t(B_\delta)\subset B_\varepsilon$ for all $t\ge0$.
An inclusion for a set of initial conditions requires existence up to
the indicated time for every point of that set. The origin is
\emph{attractive} if all solutions starting in some neighborhood
exist for all $t\ge0$ and tend to zero as $t\to\infty$.
It is \emph{globally attractive} if this holds on the whole plane.
Local asymptotic stability (LAS) means LS and attraction.
Global asymptotic stability (GAS) means LS and global attraction.
A complete flow exists in both time directions. A periodic orbit
always means a nonconstant one. A limit cycle is an isolated periodic
orbit. We count an orbit only once, regardless of its parametrization.

Pointwise convergence does not imply LS in the plane. In a
homoclinic orbit to zero the two time limits are zero. Starting
sufficiently far back on such an orbit brings the initial condition
arbitrarily close to zero, yet the solution reaches the same
nonzero point. This distinction will be essential in
\cref{sec:inversion}.

\subsection{What the algorithm receives}\label{sec:data}

We count discrete computation steps. A real number is computable
if rational approximations with error at most $2^{-p}$ can be
computed on input $p\in\N=\{0,1,\ldots\}$. Real algebraic numbers
are supplied exactly by integer polynomials and isolating intervals.
We use the following input conventions.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Polynomials.} Both components are given by finite lists
of rational coefficients. There is no degree bound unless specified.

\item \emph{Finite analytic formulas.} For the local upper bounds
we use a finite Noetherian chain. The components are polynomials
in the coordinates $z=(x,y)$ and real analytic generators
$u=(u_1,\ldots,u_m)$ satisfying
\[
 \partial_x u_i=P_i(x,y,u),\qquad \partial_y u_i=Q_i(x,y,u).
\]
The polynomials, their coefficients and $u(0)$ are given exactly
over the real algebraic numbers. The data are promised to describe
analytic germs. Arithmetic and sine with sine arguments vanishing
at zero give such chains by adjoining the corresponding cosines.
The same holds for regular reciprocals and exponentials with
algebraic initial data. For global upper bounds the fields are
defined on the plane with effective compact approximations as
specified below. The global lower bound uses only integer constants,
addition, subtraction, multiplication and sine.

\item \emph{Taylor programs.} On input a multi-index a program gives
the corresponding Taylor coefficient at zero exactly. We allow real
algebraic coefficients. Unless stated otherwise, the program also
gives effective absolute tail bounds on smaller closed complex
polydisks inside a specified disk of convergence. For an entire
input it gives them on every rational polydisk centered at zero.
The lower bounds use rational coefficients. A bound on the degree
is not part of these data even when the series terminates.

\item \emph{Effective smooth fields.} On each rational compact box
we can compute uniform approximations, with prescribed error, of the
field and each requested derivative, for example by rational
polynomials. The lower bounds will specify finite formulas and
estimates that supply this information. We distinguish expressions
regular away from zero from those also allowing smooth cutoffs.
\end{enumerate}

For a Noetherian chain the Taylor coefficients follow by repeated
polynomial differentiation. Local effective bounds follow also by
solving on rays. For complex $z$ of small norm the equation on
$0\le t\le1$ is
\[
 \frac{d}{dt}u(tz)=xP(tz,u(tz))+yQ(tz,u(tz)).
\]
Bound $P,Q$ and their derivatives on a fixed complex box about
$(0,u(0))$. Shrinking the $z$ box effectively keeps the integral
operator in the box and makes it a contraction. Picard iteration
gives a holomorphic germ with a computable bound, and Cauchy's
estimates give effective Taylor tails on smaller boxes. The promise
identifies this germ with the one in the input. If the chain is
regular globally, continuation along real segments and a finite
cover likewise supply compact approximations. In particular no
oracle for equality of arbitrary computable constants is implicit
in these conventions.

For program inputs all upper bounds concern valid names. The
algorithm need not recognize validity. A dynamical promise further
restricts these inputs. A lower bound under a promise will always
map both yes and no instances into its domain.

\subsection{Decision, semidecision and prediction}

A set of integer inputs is computably enumerable (c.e.) if a
procedure halts precisely on its members. This is semidecision of
the yes answer. A co-c.e.\ set permits semidecision of the no answer.
A $\Sigma^0_k$ predicate has $k$ alternating blocks of number
quantifiers over a computable predicate, starting with an
existential block. A $\Pi^0_k$ predicate starts with a universal
block. Thus $\Sigma^0_1$ denotes the c.e.\ sets and $\Pi^0_1$ their
complements. Write $\Delta^0_k=\Sigma^0_k\cap\Pi^0_k$.
Completeness uses computable many-one reductions, which transform
inputs preserving their answer. For an oracle reduction $\le_T$,
an algorithm may ask for the answers to instances of another
problem. Write $0'$ for the Turing degree of the halting problem.

A decision problem is \emph{limit computable} if a computable
sequence of binary predictions on each input eventually agrees
with the correct answer. Equivalently it can be decided with the
halting oracle, by the limit lemma~\cite[Theorem~16.13]{Marks2024}.
For ordinary sets this is exactly $\Delta^0_2$. Indeed, given
predictions, the oracle can decide whether there is a later change.
Conversely simulate the oracle computation for $s$ steps, answering
each halting query by a simulation for $s$ steps and using a default
prediction if necessary. The finitely many queries on the true
halting computation eventually receive their correct answers.
This proof also applies on the promised domain of valid names.
A convergent prediction need not supply a stopping rule.

Let $W_e$ be the domain of program $e$ in a standard effective
numbering. We use the following complete sets
\cite[Sections~16--17]{Marks2024}.
\begin{equation}\label{eq:complete}
\begin{array}{ll}
 \Pi^0_1 & \{e: W_e=\varnothing\},\\
 \Sigma^0_2 & \{e: W_e\text{ is finite}\},\\
 \Pi^0_2 & \{e: W_e=\N\},\quad \{e: W_e\text{ is infinite}\},\\
 \Sigma^0_3 & \{e:\N\setminus W_e\text{ is finite}\}.
\end{array}
\end{equation}
For example, $W_e=\N$ asks whether for every input there is a
finite time by which the computation halts. No sequence of
computable binary predictions can stabilize to the right answer
for every $e$ in this problem, by strictness of the hierarchy.

\subsection{Compact tests}

Uniform approximation of the field and its derivative on boxes
gives effective bounds on speed and the local Lipschitz constant.
Over a short time, Picard iteration on a slightly larger box
certifies existence and encloses the flow with arbitrary accuracy.
By subdivision and continuation one can certify that all solutions
from a rational closed ball exist through a prescribed rational
time and end in a prescribed open ball, whenever this holds.
Indeed, existence on the closed time interval persists in a
neighborhood of each initial point. The union of the solution
segments is compact by continuous dependence, and strict containment
at the final time gives a positive margin. Enumerating subdivisions,
boxes and accuracies eventually finds such a certificate.
The same method applies to sections and to the variational equation.
See also \cite[Theorem~21]{CollinsGraca2009}.

\begin{theorem}\label{thm:upper}
For effective $C^1$ fields in any finite dimension, LS belongs
to $\Pi^0_3$, LAS to $\Sigma^0_3$ and GAS to $\Pi^0_2$.
In particular, GAS is equivalent to
\begin{equation}\label{eq:compact}
 \forall m\ge1\ \exists T\in\Q_{>0}\qquad
       \Phi_T(\overline B_m)\subset B_{1/m}.
\end{equation}
\end{theorem}

\begin{proof}
For LS require for every integer $m\ge1$ some integer $n>m$
such that no rational point of $B_{1/n}$ reaches norm strictly
greater than $1/m$ at a nonnegative rational time. A strict
violation persists under approximation. A solution with finite
maximal positive time also exceeds the threshold before then,
by continuation on bounded sets. Conversely the weak bound
$1/m$ suffices by choosing $1/m<\varepsilon$. The absence of a
witness is co-c.e., giving the three quantifiers.

For a stable equilibrium attraction is uniform on each compact
subset of its basin. Given a target neighborhood, first choose
a smaller one whose forward orbits stay in the target. Each point
of the compact set reaches the smaller neighborhood at some time.
The same time works for nearby points, so a finite subcover
supplies a bound valid for the whole set. This proves necessity of
\eqref{eq:compact}, with rational times by strict containment.

Suppose \eqref{eq:compact} holds. Write $S$ for the time at $m=1$.
Solutions from $\overline B_1$ can repeat the step $S$ indefinitely.
For a witness $T_m$ and $t\ge T_m$ write $t=kS+T_m+s$ with
$k\in\N$ and $0\le s<S$. Then
\[
 \Phi_t(\overline B_1)\subseteq\Phi_{[0,S]}(\overline B_{1/m}).
\]
Continuity near zero on the fixed interval $[0,S]$ gives uniform
convergence on $\overline B_1$. Together with finite-time
continuity this gives stability. Every $\overline B_m$ enters
$B_1$, proving GAS. Each test inside the quantifiers in
\eqref{eq:compact} is c.e., giving the asserted upper bound.

For LAS use instead
\[
 \exists a\in\Q_{>0}\ \forall m\ge1\ \exists T\in\Q_{>0}
       \qquad \Phi_T(\overline B_a)\subset B_{a/(m+1)} .
\]
Uniform attraction proves necessity. Repeating the first witness
as above proves sufficiency.
\end{proof}

\section{Escape to infinity in an entire family}\label{sec:escape}

On the line a sink with no other equilibrium attracts every initial
point. In the plane a trajectory can escape even if one coordinate
moves strictly towards zero. We use the limiting value of that
coordinate to specify an input to a program. The other coordinate
can grow without bound only if the program fails to halt on that input.

\begin{theorem}\label{thm:escape}
There is a fixed formula $F_e(x,y)$ in integer constants, addition,
subtraction, multiplication and sine, polynomial in $e\in\N$, with
the following properties.
\begin{enumerate}
\item $F_e$ extends to an entire map on $\C^2$. Its real flow is
complete in both directions. The origin is its only equilibrium,
$DF_e(0)=-10I$, and there are no periodic orbits.
\item Every forward trajectory converges to zero or tends to infinity
in norm. The basin of zero contains the strip $|x|\le 1/2$.
\item There is a computable strictly increasing sequence of positive
integers $(b_j)_{j\in\N}$, independent of $e$, such that on the entire
closed disk
\[
 K_j=(24,b_j)+\overline B_{1/1000}
\]
all initial points converge to zero if $j\in W_e$ and all escape to
infinity if $j\notin W_e$.
\item The origin is globally asymptotically stable if and only if
$W_e=\N$.
\end{enumerate}
Thus $\GAS$ is $\Pi^0_2$-complete even on this family.
\end{theorem}

The construction uses horizontal lines $|y|=n\pi$ with positive integer
labels $n$. At an accepted label there will be vertical segments
arbitrarily far out that obstruct escape. At a missing label a narrow
region just above the line in the $(|x|,|y|)$ plane will be invariant.
We first construct the function distinguishing the two kinds of label.

\subsection{A function on horizontal bands}

The following form of the Diophantine encoding retains one real
coordinate for the label. The construction uses the rounding and
approximation arguments of \cite[Section~9.1.3]{Poonen2014} and
\cite[Section~3]{LiuRates}. The number of integer witnesses plays
no role.

\begin{lemma}\label[lemma]{lem:score}
Let $E\subseteq\N\times\{1,2,\ldots\}$ be computably enumerable.
There is a nonnegative function $H_e(x,y)$ given by a fixed formula
of the kind in \cref{thm:escape}, even in each variable and with
$H_e(0,0)=9$. For every $n\ge1$ it satisfies the following conditions.
\begin{enumerate}
\item If $(e,n)\notin E$, then $H_e(x,y)>1$ whenever
$\big||y|-n\pi\big|\le 1/64$.
\item If $(e,n)\in E$, there is $\eta>0$ and there are arbitrarily
large $R>0$ such that $H_e(\pm R,y)<1/4$ whenever
$\big||y|-n\pi\big|<\eta$.
\end{enumerate}
All sine arguments are independent of $e$ and vanish at $(0,0)$.
\end{lemma}

\begin{proof}
By the Davis--Putnam--Robinson--Matiyasevich theorem
\cite[Theorem~8.1]{Poonen2014}, there is an integer polynomial
$p(e,\ell,k)$, even in $\ell$, such that for $e\in\N$ and $n\ge1$,
\[
 (e,n)\in E\quad\Longleftrightarrow\quad
 \exists k\in\Z^m\quad p(e,n,k)=0 .
\]
Indeed one can encode the pair $(e,n^2)$ by the integer
$(e+n^2)^2+e$, use the theorem for the resulting subset of $\Z$,
and substitute $(e+\ell^2)^2+e$ for the integer argument.

For $d\ge\max(1,\deg_{\ell,k}p)$ expand
$P_e(z,y,w)=z^d p(e,y/z,w/z)$ as a polynomial. Write $X=(z,y,w)$
and take a nonnegative integer-coefficient polynomial $M_e(X)$ in
$e,X$ bounding $\|\nabla P_e\|_1$ on the closed unit box about $X$
in the sup norm. Such a bound follows by summing absolute monomial
bounds for the partial derivatives, using $2+X_i^2$ in place of the
magnitude of the $i$th coordinate. Put
\[
 B=4(1+M_e(X)),\qquad
 \mathcal H_e(X)=(z-3)^2+B^2\Big(P_e(X)^2+\sin^2 z+
             \sin^2 y+\sum_{i=1}^m\sin^2 w_i\Big).
\]
If $\mathcal H_e(X)\le1$, then $2\le z\le4$. Each sine has
magnitude at most $1/B$, so rounding to the nearest multiples of
$\pi$ gives $X_*=(\pi,\pi\ell,\pi k)$ with
$\|X-X_*\|_\infty\le 2/B$. Hence
\[
 \pi^d |p(e,\ell,k)|=|P_e(X_*)|
 \le \frac{1+2M_e(X)}{B}<1.
\]
The integer $p(e,\ell,k)$ must vanish. Conversely, at each such
witness tuple $\mathcal H_e(X_*)=(\pi-3)^2<1/4$.

Now set $h_i(x)=x\sin(x^{2i-1})$ for $1\le i\le m+1$ and
\[
 H_e(x,y)=\mathcal H_e\big(h_1(x),y,h_2(x),\ldots,h_{m+1}(x)\big).
\]
This formula has the stated symmetry and value at zero. The first
assertion follows by rounding, since $|\ell|=n$ throughout the
indicated band whenever $\mathcal H_e\le1$.

For the second assertion we can approximate any fixed vector
$a\in\R^{m+1}$ by $h(R)$ at arbitrarily large $R$. Start at a large
$T>\|a\|_\infty$. In step $i$, advance the current argument until
$h_i=a_i$. A length of $2\pi T^{2-2i}$ suffices, since the phase
$x^{2i-1}$ advances by at least $2\pi$ and the two sine extrema
bracket the target after multiplication by $x$. The later steps
have total length $O(T^{-2i})$. Throughout the construction
$h_i'=O(T^{2i-1})$, so at the final argument $R$ the error in this
coordinate is $O(T^{-1})$. Apply this to $a=(\pi,\pi k)$ for a witness
at $n$. Continuity of $\mathcal H_e$ in a neighborhood of the fixed
tuple $(\pi,n\pi,\pi k)$ supplies a width $\eta$ independent of the
chosen approximation. Evenness gives both signs in each coordinate.
\end{proof}

\subsection{The vector field and its completeness}

Choose positive integers $n_j$ in strictly increasing order and
integers $b_j$ satisfying
\begin{equation}\label{eq:test-heights}
 \big|b_j-n_j\pi-1/80\big|<1/2000 .
\end{equation}
The density of the multiples of $\pi$ modulo one and a search for
certified strict inequalities give computable sequences. The $b_j$
are positive and strictly increasing. The range of $j\mapsto n_j$
is decidable. Accept $n$ if it is outside this range or if $n=n_j$
and $j\in W_e$. This defines a single c.e. relation $E$ for
\cref{lem:score}. All labels are accepted precisely when $W_e=\N$.

Write $H=H_e(x,y)$ for the resulting function and define
\begin{equation}\label{eq:auxiliary}
\begin{aligned}
 A&=\frac{2H-1}{1+H}-\frac{2}{1+y^2}-(16+x^2)\sin^2 y,
 &D&=\sin^2 y+\frac1{1+x^2},\\
 G_e(x,y)&=\big(x(1+y^2)(-1+x^2 A),\,-yD\big).
\end{aligned}
\end{equation}
The positive factor in
\[
 P_e^*=(1+H)(1+x^2)G_e
\]
clears all denominators, including $1+y^2$ in the first component.
After cancellation $P_e^*$ is entire and given by the prescribed
operations. Since $H_e(0,0)=9$, we have $DP_e^*(0)=-10I$.
We will use $G_e$ only to compute signs and ratios of derivatives
along the resulting orbits.

To ensure completeness with sine alone we slow the motion across
a sequence of distant annuli. Following the crossing-time argument
in \cite[Section~4]{LiuRates}, let $s=x^2+y^2$ and define
\begin{equation}\label{eq:sine-field}
 C(s)=(1-s^2\sin^4 s)^2+2s^2\sin^8 s,\qquad
 F_e=C(s)^M P_e^* .
\end{equation}
The summands cannot vanish together and $C(0)=1$. Since every sine
is bounded on the real line, there is a fixed integer $d$ such that
$|2(x,y)\cdot P_e^*(x,y)|\le K_e(1+s)^d$ with $K_e>0$.
Fix $M>d+6$.

There are arbitrarily large $a>0$ with $a\sin^2 a=1$, by continuity
between successive zeros and maxima of $\sin^2$. Then $C(a)=2/a^2$.
Since $C'(s)=O((1+s)^4)$ on the positive ray, we have
$C(s)\le 3/a$ on $[a,a+a^{-6}]$ for all sufficiently large such $a$.
There $|\dot s|\le K'_e a^{d-M}$ for a fixed $K'_e>0$. A traversal
of this interval in either direction therefore takes at least
$a^{M-d-6}/K'_e$ units of time. An unbounded solution would have to
cross arbitrarily distant such intervals. The continuation theorem
now gives completeness in both directions.

\subsection{Which trajectories escape?}

We prove the remaining assertions of \cref{thm:escape}. Write
$u=|x|$, $v=|y|$. Both axes are invariant, $v$ decreases strictly
when positive, and $A\le2$. For $v\le1$ the bound $\sin v\ge v/2$
gives
\[
 A\le \frac{2v^2}{1+v^2}-16\sin^2 v\le0 .
\]
Thus on the horizontal axis every nonzero point moves towards the
origin. There is no other equilibrium and no periodic orbit.
When $u\le1/2$ we have $-1+u^2 A\le-1/2$. In this strip both
coordinates remain bounded in forward time. The factor multiplying
$G_e$ has a positive minimum on each compact rectangle, as does $D$.
It follows that trajectories in the strip converge to zero.

\begin{lemma}\label[lemma]{lem:escape-limit}
Every trajectory of $F_e$ either converges to zero or satisfies
$u\to\infty$ and $v\to n\pi$ for a missing label $n$.
\end{lemma}
\begin{proof}
If $v\to0$, the trajectory eventually has $v\le1$ and $A\le0$.
The same compact rectangle argument gives convergence to zero.
Suppose $v\to L>0$. Then $u\to\infty$. Otherwise the trajectory
would visit a compact rectangle away from $y=0$ at arbitrarily large
times. On a slightly larger such rectangle the speed is bounded
and $-\dot v$ has a positive lower bound. Hence each visit costs a
fixed positive decrease of $v$ on a subsequent interval of fixed
positive length. Taking disjoint intervals gives a contradiction.

If $\sin L\ne0$, the term $-x^2\sin^2 y$ forces $A$ to be negative
eventually, contradicting $u\to\infty$. Thus $L=n\pi$. If $n$ is
accepted, wait until $v$ lies within the width $\eta$ in
\cref{lem:score}. Choose the corresponding $R$ larger than the current
$u$. At $u=R$ we have $H<1/4$ and hence $A<0$ as long as $v$
remains in that band. Since $v$ decreases to $n\pi$, this rules out
any outward crossing of $u=R$.
\end{proof}

For $n\ge1$ consider the closed region
\begin{equation}\label{eq:escape-strip}
 u\ge16,\qquad \frac1{8u}\le v-n\pi\le\frac1{64}.
\end{equation}
The two alternatives in \cref{fig:strip} distinguish the answer for
input $j$ even when the program fails to halt on some smaller input.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,x=1cm,y=1cm]
\colorlet{strip}{teal!75!black}
\colorlet{gate}{blue!55!black}
\begin{scope}
 \node at (2.45,3.25) {Missing label};
 \fill[strip!11] (0.6,2.4)--(5.45,2.4)
  --plot[domain=5.45:0.6,samples=65] (\x,{19.2/(16+10*(\x-0.6))})--cycle;
 \draw[->] (0,0)--(5.72,0) node[right] {$u$};
 \draw[->] (0,0)--(0,2.85) node[right] {$v-n\pi$};
 \draw[densely dotted] (0,2.4)--(.6,2.4) (.6,0)--(.6,1.2);
 \draw[strip,thick] (5.45,2.4)--(.6,2.4)--(.6,1.2)
  plot[domain=.6:5.45,samples=65] (\x,{19.2/(16+10*(\x-0.6))});
 \node[below] at (.6,0) {$16$};
 \node[left] at (0,2.4) {$\frac1{64}$};
 \node[strip] at (3.5,1.5) {invariant region};
 \node[strip,below] at (2.1,.66) {$\frac1{8u}$};
 \foreach \x in {1.35,2.9,4.6} {
   \draw[->,strip,thick] (\x,2.65)--(\x,2.1);
   \draw[->,strip,thick] (\x,{19.2/(16+10*(\x-.6))-.14})
     --(\x,{19.2/(16+10*(\x-.6))+.3});
 }
 \draw[->,strip,thick] (.32,1.75)--(1.05,1.75);
\end{scope}
\begin{scope}[xshift=7.05cm]
 \node at (2.45,3.25) {Accepted label};
 \fill[gate!9] (0,.4) rectangle (5.45,2.4);
 \draw[->] (0,1.4)--(5.72,1.4) node[right] {$u$};
 \draw[->] (0,0)--(0,2.85) node[right] {$v-n\pi$};
 \draw[densely dotted] (0,.4)--(5.45,.4) (0,2.4)--(5.45,2.4);
 \node[left] at (0,.4) {$-\eta$};
 \node[left] at (0,2.4) {$\eta$};
 \foreach \x/\j in {1/1,2.55/2,4.1/3} {
  \draw[gate,thick] (\x,.4)--(\x,2.4);
  \node[below,gate] at (\x,.4) {$R_{\j}$};
  \foreach \y in {.9,1.9} \draw[gate,thick,->] (\x+.36,\y)--(\x-.36,\y);
 }
 \node[gate] at (5,1.9) {$\cdots$};
\end{scope}
\end{tikzpicture}
\caption{The arrows show the signs of normal components.
At a missing label the trajectory cannot leave the shaded region.
At an accepted label there are arbitrarily distant vertical
segments across which motion is only to the left. The panels
use different vertical scales.}\label{fig:strip}
\end{figure}

\begin{lemma}\label[lemma]{lem:escape-strip}
Every trajectory starting in \eqref{eq:escape-strip} escapes if $n$
is missing and converges to zero if $n$ is accepted.
\end{lemma}
\begin{proof}
Suppose $n$ is missing. Throughout this region we have $H>1$ and
$2/(1+y^2)<1/5$. At $u=16$,
\[
 A\ge 1/2-1/5-272/4096>1/5 .
\]
On the lower boundary,
\[
 A\ge 1/2-1/5-(1+16/u^2)/64>1/4,\qquad
 D\le 65/(64u^2).
\]
Writing primes for the derivatives given by $G_e$ yields
\[
 \left(v-n\pi-\frac1{8u}\right)'
 \ge -\frac{65v}{64u^2}+\frac{(1+v^2)(u^2/4-1)}{8u}>0 ,
\]
since $(u^2/4-1)/(8u)\ge63/128$ for $u\ge16$. At the upper
boundary $v'<0$. These signs give forward invariance, also for
$F_e$. In particular $v$ stays above $n\pi$, so
\cref{lem:escape-limit} gives escape.

Suppose $n$ is accepted. If the trajectory escapes, the limiting
height must be a strictly smaller multiple of $\pi$ by
\cref{lem:escape-limit}. Thus the trajectory traverses the band
$n\pi-2\le v\le n\pi-1$. Here $\sin^2 v\ge1/2$, so $A\le-6$
and $D\le2$. Along the trajectory
\[
 \frac{d(u^{-2})}{d(-\log v)}
 =\frac{2(1+v^2)(u^{-2}-A)}{D}\ge 6(1+v^2).
\]
A full traversal increases $u^{-2}$ by at least
$6\int_{n\pi-2}^{n\pi-1}(v+1/v)\,dv\ge12$. This puts the
trajectory in $u<1/2$, where it converges to zero, a contradiction.
\end{proof}

\begin{proof}[Completion of the proof of \cref{thm:escape}]
On $K_j$, \eqref{eq:test-heights} gives $u\ge23$ and
$0.011\le v-n_j\pi\le0.014$. Thus $K_j$ lies in
\eqref{eq:escape-strip} with $n=n_j$. If $W_e=\N$,
\cref{lem:escape-limit} gives global attraction, and the hyperbolic
sink is stable. If $j\notin W_e$, every point of $K_j$ escapes.
The reduction substitutes $e$ in a fixed formula. Its sine arguments
vanish at zero, so all Taylor coefficients there are rational and
computable. Bounds on complex polydisks follow by expression
evaluation with absolute majorants, giving effective Taylor tails
by Cauchy's inequalities. Completeness of the totality problem
\cite[Proposition~17.4]{Marks2024} and \cref{thm:upper} give the
classification.
\end{proof}

\begin{corollary}\label[corollary]{cor:gas-dimensions}
In every fixed dimension $n\ge2$, GAS is $\Pi^0_2$-complete for
finite arithmetic and sine formulas, entire Taylor programs with
rational coefficients and effective tails, and effective smooth
fields. Hardness holds even for complete flows with no periodic
orbits and a unique equilibrium at zero with linearization $-10I_n$.
\end{corollary}
\begin{proof}
For $n>2$, extend the field of \cref{thm:escape} by
\[
 \dot z=F_e(z),\qquad \dot w=-10w,
 \qquad (z,w)\in\R^2\times\R^{n-2}.
\]
The invariant plane $w=0$ gives necessity of planar GAS.
Conversely, $w(t)=e^{-10t}w(0)$ preserves stability and gives
convergence of the added coordinates. The flow remains complete,
and every equilibrium or periodic orbit must lie in $w=0$.
The extension is effective in all three representations.
The upper bound follows from \cref{thm:upper}.
\end{proof}

\subsection{One fixed basin}

We next fix the field and vary only the initial point. The proof
uses an ordering of the trajectories that also limits the possible
behavior of polynomial fields.

\begin{proposition}\label[proposition]{prop:ray}
Suppose a $C^1$ planar field has a sink at zero, the coordinate axes
are invariant, and $\dot y<0$ for $x\ge0$, $y>0$. At each height
$b>0$ the set of positive $x$ such that $(x,b)$ belongs to the basin
is an initial interval, possibly empty. If the field is polynomial
of degree at most $d$, then for fixed $a>0$ membership of $(a,b)$
is monotone in $b$ on at most $d+1$ successive intervals covering
$(0,\infty)$.
\end{proposition}
\begin{proof}
A convergent trajectory from $(x,b)$ with $x>0$ crosses every
lower positive height. A trajectory starting to its left remains to
its left at each such height, by uniqueness for $dx/dy=\dot x/\dot y$.
Indeed the latter trajectory is bounded between the vertical axis and
the graph of the former, which extends continuously to height zero.
It continues forward and cannot stop descending at a positive height
by strict vertical drift on compact sets. The bound by the convergent
graph implies convergence to zero.

Fix an interval on which $\dot x(a,y)\le0$. Starting at $x=a$ at a
higher height in this interval, a trajectory stays in $0\le x\le a$
until it reaches the lower height. Thus membership at the lower
height implies membership at the higher one. If $\dot x(a,y)\ge0$,
a convergent trajectory from $x=a$ at the higher height reaches the
lower height at $x\ge a$, giving the converse implication. The
polynomial $\dot x(a,y)$ either vanishes identically or has at most
$d$ positive zeros, proving the bound.
\end{proof}

In particular, along any fixed vertical ray the membership function
for such a polynomial field is eventually constant. This does not
give an algorithm to locate the transitions.

\begin{theorem}\label{thm:basin}
For one field of \cref{thm:escape}, membership in the basin $U$
of zero is c.e.-complete on the integer points of the ray
$\{(24,b):b>0\}$. The same holds for reaching $B_{1/4}$.
Each of the distance functions to $U$, $U^c$ and $\partial U$
has Turing degree $0'$.
\end{theorem}
\begin{proof}
Fix $e$ such that $W_e$ is the halting set. Membership in $U$ is
equivalent to reaching $B_{1/4}$, since this ball is in the basin.
Entry can be certified at a rational time, so $U$ is effectively
open. The centers of $K_j$ give hardness, with every initial point
of $K_j$ giving the same answer.

For a rational point $q$ and rational $r>0$, the condition
$\operatorname{dist}(q,U)<r$ is c.e. by intersection of effectively
open sets. The condition $\operatorname{dist}(q,U^c)>r$ is c.e. by
testing containment of $q+\overline B_r$ in $U$ by a finite subcover.
The halting oracle computes both distances at rational points to
arbitrary precision by these comparisons. Since $U$ is nonempty,
proper and open,
\[
 \operatorname{dist}(q,\partial U)
 =\operatorname{dist}(q,U)+\operatorname{dist}(q,U^c).
\]
The unit Lipschitz bound extends the computations to real arguments.

Conversely, at the center of $K_j$ each of the first two distances
is either zero or at least $1/1000$. Knowing either one to precision
$1/4000$ decides whether $j\in W_e$. For the boundary distance consider
the segment $S_j=[0,24]\times\{b_j\}$. If $j\notin W_e$, the segment
begins in $U$ and ends outside it, so meets $\partial U$. If
$j\in W_e$, its closed $1/1000$-neighborhood is contained in $U$.
Indeed, at each height in that neighborhood the portion of $K_j$
at that height lies in $U$, as do all points between it and the
vertical axis by \cref{prop:ray}. Points just to the left of the
axis are in the attracting strip. Thus the minimum boundary distance
along $S_j$ is either zero or at least $1/1000$. A finite mesh
and the unit Lipschitz bound recover this distinction from any
oracle computing the distance.
\end{proof}

The uniform margin in \cref{thm:basin} concerns perturbations of the
initial point. It makes no assertion about perturbations of the
field. The reduction uses one fixed target ball and one integer
coordinate of the initial condition.

\section{Instability under global attraction}\label{sec:inversion}

Inversion exchanges zero and infinity. We reverse time as well, so
each trajectory escaping to infinity in \cref{sec:escape} gives a
trajectory leaving zero in the new coordinates. All trajectories of
the new field converge to zero in forward time. We choose the speed
so that the field extends smoothly across zero with every derivative
there equal to zero.

For $\sigma\ge1$ we use the local Gevrey class of order $\sigma$.
On each compact set the derivatives of total order $n$ must be
bounded by $C^{n+1}(n!)^\sigma$ for some $C$ independent of $n$.
Order one gives real analyticity.

\begin{theorem}\label{thm:inversion}
There is a family $Y_e$ given off zero by one formula in rational
operations, sine and exponential, with $Y_e(0)=0$, satisfying the
following properties.
\begin{enumerate}
\item Each field is globally Lipschitz, real analytic off zero and
smooth and flat at zero. The same fields belong to every Gevrey
class of order $\sigma>1$.
\item The closed unit disk is positively invariant and absorbs
every trajectory. Every trajectory converges to zero in forward
time, for every $e$.
\item The origin is Lyapunov stable if and only if $W_e=\N$.
Otherwise a nonempty open set consists of points on nonconstant
homoclinic orbits to zero.
\end{enumerate}
Thus $\LS$, $\LAS$ and $\GAS$ coincide and are $\Pi^0_2$-complete
on this family.
\end{theorem}

\subsection{Two estimates for smooth extensions}

The double exponential used below gives all Gevrey orders
$\sigma>1$ at once. We record the estimates also for use with
smooth cutoffs. Write $\|\cdot\|_\infty$ for the sup norm on the
complex coordinate space.

\begin{lemma}\label[lemma]{lem:small-disk}
Let $U\ge1$ on a set of real points $w$. Consider finitely many
real formulas using constants, arithmetic, sine and reciprocals.
Suppose the input coordinates and the values of all reciprocal
operations are bounded in magnitude by $C U(w)^d$ on this set.
For some $c>0$ and integer $L\ge1$, all subexpressions are holomorphic
on the complex polydisk
\[
 \|\zeta-w\|_\infty<c U(w)^{-L}.
\]
On that polydisk their magnitudes and first partial derivatives
are bounded by a polynomial in $U(w)$, and their values differ from
those at $w$ by at most $1/4$. The constants can be found effectively
from the formulas and the input bounds.
\end{lemma}
\begin{proof}
Induct on the formulas, shrinking the radius by polynomial factors
in $U(w)$ as needed. Sums and products preserve polynomial bounds
on values and first derivatives. At a sine operation, the argument
varies by at most $1/4$ from a real value. Both sine and cosine
are bounded on this strip. At a reciprocal, the denominator at
$w$ has magnitude at least $1/(C U(w)^d)$. The previous derivative
bound along straight segments lets us limit its variation to half
this value by shrinking the polydisk. The reciprocal and its first
derivatives then have polynomial bounds. After each operation one
further shrinkage using the new derivative bound limits the variation
to $1/4$.
\end{proof}

\begin{lemma}\label[lemma]{lem:gevrey}
Let a function on a real open set admit, at each point $w$, a
holomorphic extension to a polydisk of radius $c U(w)^{-L}$ with
bound
\[
 C U(w)^d\exp\big(-c\exp(c U(w))\big),\qquad U(w)\ge1,
\]
for positive constants $c,C,L,d$. Then it satisfies the derivative
bounds of every Gevrey order $\sigma>1$. Where $U$ tends to infinity
on approach to the boundary, extension by zero is smooth and flat
with the same bounds. The assertions apply locally, and the bounds
are effective given the constants.
\end{lemma}
\begin{proof}
Cauchy's inequalities bound a derivative of order $n$ by
\[
 C_1^{n+1}n!\, U^{Ln+d}\exp\big(-c\exp(cU)\big).
\]
For each fixed $n$ this tends to zero as $U\to\infty$. Extending
successive derivatives by zero gives the derivatives of the
extension. Indeed, on a coordinate segment from a boundary point to
an interior point, apply the mean value theorem on the last component
inside the open set, using continuity at its left endpoint. The
difference quotient tends to zero by the bound for the next derivative.

For any integer $p\ge1$ the last exponential is bounded by
$\exp(-c_p U^p)$ with $c_p=c^{p+1}/p!$. Maximizing
$t^{(Ln+d)/p}\exp(-c_p t)$ over $t\ge0$ and using
$n!\ge(n/\exp(1))^n$ gives the bound
$C_p^{n+1}(n!)^{1+L/p}$ for the derivative. Taking $p$ sufficiently
large proves the assertion for any prescribed $\sigma>1$.
\end{proof}

\subsection{The inverted field}

Take $P_e^*$ from \cref{sec:escape}. For $z=(x,y)$ and $s=|z|^2$
define
\begin{equation}\label{eq:inversion-fields}
\begin{aligned}
 m(s)&=\exp\big(1-\exp(s)\big), & X_e(z)&=m(s)P_e^*(z),\\
 \iota(w)&=w/|w|^2, &
 Y_e(w)&=(2ww^\top-|w|^2 I)X_e(\iota(w))\quad(w\ne0).
\end{aligned}
\end{equation}
Set $Y_e(0)=0$. The entire field $X_e$ has the same oriented orbits
as $F_e$. We first check regularity, and then prove the stability
assertions.

\begin{proof}[Proof of \cref{thm:inversion}]
\emph{Regularity at zero.}
Fix $R>0$ and consider $0<r=|w|\le R$. Put $U=1+r^{-2}$.
Extend $s$ to complex coordinates by the sum of squares without
conjugation. At the inverted argument it becomes
$1/(\zeta_1^2+\zeta_2^2)$.
Apply \cref{lem:small-disk} to this reciprocal, the inversion and
$P_e^*(\iota(w))$. The complex reciprocal differs from $r^{-2}$
by at most $1/4$, so the real part of its exponential is at least
$\exp(r^{-2}-1/4)\cos(1/4)$. The remaining factors have polynomial
bounds in $U$. Thus the inverted field satisfies \cref{lem:gevrey},
which proves smoothness, flatness and the asserted Gevrey bounds.
These estimates also supply effective smooth data. At rational
points each derivative can be evaluated by the formula off zero
and by flatness at zero. The effective bounds for the next derivatives
give uniform approximations on compact boxes by a mesh.

\emph{Completeness.}
The real field $X_e$ and its first derivatives are bounded since
$P_e^*$ and its derivatives have polynomial growth. With
$z=\iota(w)$ and $\|D\iota(w)\|=r^{-2}$, differentiation gives
\[
 \|DY_e(w)\|\le 6r|X_e(z)|+\|DX_e(z)\| .
\]
This is bounded because $X_e(0)=0$ and $r|z|=1$. Thus both fields
are globally Lipschitz and complete. Since $F_e$ is complete too,
the time change from $F_e$ to $X_e$ traverses the same full orbits.
Indeed a finite endpoint of one time parameter would put the
corresponding orbit segment in a compact set, where the speed ratio
is bounded above and below by positive constants.

\emph{Global attraction.}
Let $\Phi_t$ and $\Psi_t$ be the flows of $X_e$ and $Y_e$.
Since $-D\iota(\iota(w))=2ww^\top-r^2 I$, the chain rule and
uniqueness give
\begin{equation}\label{eq:inversion-flow}
 \Psi_t(w)=\iota\big(\Phi_{-t}(\iota(w))\big)
 \qquad(w\ne0,\ t\in\R).
\end{equation}
Every nonzero trajectory of $X_e$ tends to infinity in backward
time. For $y\ne0$, $|y|$ increases strictly backward. If it is
bounded, the argument on compact rectangles in \cref{lem:escape-limit}
excludes arbitrarily late visits in backward time to any bounded
set, since $|y|$ is bounded away from zero. On the horizontal axis
$|x|$ increases backward and cannot have a finite positive limit.
Thus \eqref{eq:inversion-flow} gives forward convergence to zero
for every initial point of $Y_e$.

For $|z|\le1$, \eqref{eq:auxiliary} gives $A\le0$ and
$D\ge1/(1+x^2)$, whence $z\cdot P_e^*(z)\le-|z|^2$.
If $r\ge1$, then $z=\iota(w)$ satisfies $|z|\le1$ and
\[
 w\cdot Y_e(w)=r^4 z\cdot X_e(z)\le -m(1)r^2 .
\]
This proves positive invariance and absorption by the closed unit
disk, with a common strict inward estimate.

\emph{Stability.}
If $W_e=\N$, then $X_e$ has a globally asymptotically stable
origin by \cref{thm:escape} and the positive time change. Given
$\varepsilon>0$, the forward images of $\overline B_{1/\varepsilon}$
are uniformly bounded by uniform attraction on compact sets and
finite-time continuity. Choose $M$ such that all these images lie
in $B_M$. For $0<|w|<1/M$, the point $\iota(w)$ cannot enter
$\overline B_{1/\varepsilon}$ in backward time. By
\eqref{eq:inversion-flow}, $|\Psi_t(w)|<\varepsilon$ for all
$t\ge0$.

If $j\notin W_e$, every point of $K_j$ escapes forward for $X_e$.
Thus the orbits of $Y_e$ through $\iota(K_j)$ converge to zero at
both ends of time. Starting arbitrarily far back on any one of
these orbits violates Lyapunov stability. The set $\iota(K_j)$ has
nonempty interior. Since global attraction always holds, all three
decisions reduce to $\GAS$ and the upper bound follows from
\cref{thm:upper}. The converse reduction from totality proves
completeness.
\end{proof}

For the fixed index in \cref{thm:basin}, determining whether a
nonzero rational point lies on a homoclinic orbit of $Y_e$ is
co-c.e.-complete. By \eqref{eq:inversion-flow} and the dichotomy
in \cref{lem:escape-limit}, the complement asks whether the inverse
point belongs to the basin of $X_e$. The inversions of the test
centers are rational and supply the lower bound.

\begin{remark}\label[remark]{rem:uniform-lipschitz}
The Lipschitz constant in \cref{thm:inversion} can be made independent
of $e$ while retaining the same inward estimate. Take
$D_e=(1+e)^d$ with $d\ge\deg_e H_e$. In the formula for $P_e^*$,
replace $H_e$ throughout by
\[
 \widehat H_e=H_e+10(D_e-1)\big(1-\sin^2(h_1(x)/2)\big),
\]
then divide the resulting field by $D_e$ before multiplying by
$m(s)$. The extra term is nonnegative and vanishes at the target
$h_1=\pi$ in the approximation proof of \cref{lem:score}. Thus both
band estimates still hold, with a possibly smaller width $\eta$.
Also $1+\widehat H_e(0,0)=10D_e$. For $|z|\le1$ we have
$|h_1(x)|\le1$, so $1+\widehat H_e\ge D_e$ and the inward estimate
is unchanged. After cancellation $P_e^*$ is affine in $H_e$.
Consequently the new $X_e$ is a finite sum of fixed fields of the
form $m(s)$ times arithmetic and sine expressions, with bounded
coefficients $e^k/D_e$, $0\le k\le d$. This gives a uniform bound
on $DX_e$, and the estimate for $DY_e$ gives one for $DY_e$ as well.
\end{remark}

\section{Small periodic orbits and the two local tests}\label{sec:smooth}

The preceding reduction makes stability hard even without periodic
orbits. Allowing periodic orbits to accumulate at zero gives the full
third level of the hierarchy. The examples below have a prescribed
rotation as their entire Taylor series.

\begin{theorem}\label{thm:smooth}
For effective smooth planar fields, LS is $\Pi^0_3$-complete and
LAS is $\Sigma^0_3$-complete. Each lower bound holds for a fixed
formula with one natural number parameter, rational operations,
sine, exponentials and smooth extensions by zero as specified below.
The fields belong to every Gevrey class of order greater than one.
They have complete flow, sole equilibrium zero, angular speed one,
Taylor series $Jz$ at zero and monotone radius. Every periodic orbit
is a circle with a double zero of the return displacement.
\end{theorem}

\begin{proof}
Use \cref{lem:score} with $(e,n)\in E$ if and only if $n-1\in W_e$.
Call the other positive integers missing. Define
\[
 d(t)=\exp(-\exp t),\qquad
 \chi(a)=
 \begin{cases}
 d(1/a),&a>0,\\
 0,&a\le0 .
 \end{cases}
\]
For $z=(x,y)\ne0$ put $T=1/|z|^2$ and set
\begin{equation}\label{eq:cutoff}
\begin{aligned}
 Q_e(z)&=
 \begin{cases}
 d(q^2)\chi(1-H_e(q,T)),& y\ne0,\quad q=x/y,\\
 0,& y=0 ,
 \end{cases}\\
 b_e(z)&=d(T)(\sin^2 T+Q_e(z)),\qquad b_e(0)=0,\\
 \dot z&=Jz\pm b_e(z)z .
\end{aligned}
\end{equation}
The first term in $b_e$ extends flatly by \cref{lem:small-disk,lem:gevrey}
with $U=1+T$. For the other term, on the open set $y\ne0$,
$a=1-H_e(q,T)>0$, use
\[
 U=1+T+q^2+1/a .
\]
On a fixed compact box all inputs and reciprocals in the
arithmetic and sine expressions $T,q^2,1/a$ have polynomial bounds
in $U$, since $1/|y|=\sqrt{T(1+q^2)}$. By \cref{lem:small-disk}
all three arguments vary by at most $1/4$ in a complex polydisk
of radius $cU^{-L}$. Their maximum at the real point is at least
$(U-1)/3$. Thus the product of the three factors $d$ on that
polydisk has modulus at most $C\exp(-c'\exp(U/3))$.
As $U$ tends to infinity at every finite boundary point of the
active region, \cref{lem:gevrey} gives the asserted regularity and
flatness. To evaluate a derivative near $a=0$ after excluding
small $|z|$ and $|y|$, either certify $a>0$ or certify that $a$
is below a positive threshold where the derivative is smaller than
the prescribed error. These tests overlap. Near the origin and
the axis use $T$ and $T(1+q^2)$, respectively. Effective bounds
on one higher derivative give uniform approximation.

The radial and angular velocities are $\dot r=\pm r b_e(z)$
and $\dot\theta=1$. Since $0\le b_e\le2$, both fields are complete
and the origin is their only equilibrium. Every periodic orbit has
constant radius and hence $T=n\pi$ for some $n\ge1$.
During each open half-turn $x/y$ ranges through the whole real
line. At an accepted label some such value has $H_e(q,n\pi)<1/4$,
so the corresponding circle cannot be invariant. At a missing
label $Q_e$ vanishes throughout a band about the circle. The
autonomous radial velocity there has a double zero, since
$T=r^{-2}$ has nonzero derivative. If $\dot u=c u^2+O(u^3)$
in the radial offset $u$, the time-$2\pi$ displacement is
$2\pi c u^2+O(u^3)$.

For the plus sign, infinitely many missing labels give arbitrarily
small invariant circles and hence LS. With only finitely many,
choose a positive radius below all the circles, or any positive
radius if there are none. Every nonzero start below that radius
reaches it. Otherwise the nondecreasing return radii would have a
positive fixed limit at or below it. Thus LS fails. For the minus
sign, LS always holds. The same return argument with decreasing
radii gives LAS precisely when there are finitely many missing
labels. We have proved
\[
 \LS(+)\iff\N\setminus W_e\text{ is infinite},\qquad
 \LAS(-)\iff\N\setminus W_e\text{ is finite}.
\]
Apply \eqref{eq:complete} and \cref{thm:upper}.
\end{proof}

\begin{corollary}\label[corollary]{cor:local-dimensions}
In every fixed dimension $n\ge2$, LS is $\Pi^0_3$-complete and
LAS is $\Sigma^0_3$-complete for effective smooth fields.
Both hardness statements hold for complete flows with a unique
equilibrium and for fields belonging to every Gevrey class of
order greater than one.
\end{corollary}
\begin{proof}
For $n>2$, adjoin $\dot w=-10w$ on $\R^{n-2}$ to each field in
\cref{thm:smooth}. Restriction to $w=0$ gives the planar tests.
Conversely, the added coordinates never increase in norm and
converge to zero, so both stability and local attraction pass
from the plane to the product. The linear extension preserves
completeness, uniqueness of the equilibrium and the Gevrey bounds.
Apply \cref{thm:upper} for the upper bounds.
\end{proof}

\subsection{Real analyticity away from the equilibrium}

The cutoff in \eqref{eq:cutoff} introduces nonanalytic points away
from zero. We can obtain the same complexities with no such points
by changing the representation. A single additional entire function
suffices. We give its coefficients to specify exactly where the
computational information enters.

\begin{lemma}\label[lemma]{lem:interpolation}
There is a fixed entire function $B$ with computable rational
Taylor coefficients and effective complex tails such that, writing
$I$ and $A$ for its even and odd parts, the functions
\[
 L_e(T)=\exp(1-\exp T)
          \big(I(T)^2+A(2^eT)^2\big)
\]
are nonnegative on the real axis, $L_e(0)=1$, and the positive
zeros of $L_e$ are precisely $2n+1$ for $n\notin W_e$.
Each is double. Each $L_e$ has computable rational coefficients
and effective tails.
\end{lemma}

\begin{proof}
Use one computable enumeration of all pairs $(e,n)$ with $n\in W_e$,
without repetitions and with at most one pair per stage $t\ge1$.
When a pair occurs write $j_t=2^e(2n+1)$. For integers $k\ge1$ put
\[
 D_k(s)=1-(s/k)^{2k},\qquad
 I(s)=\prod_{k\ \mathrm{odd}}D_k(s),\qquad
 C_j(s)=\prod_{k\ne j}D_k(s),
\]
where all products use positive indices. Set
\[
 A(s)=\sum_{t\ \mathrm{with\ a\ pair}}2^{-t^2}s^{2t+1}C_{j_t}(s),
 \qquad B(s)=I(s)+A(s).
\]
On $|s|\le R$, $R\ge1$, indices $k>2R$ contribute at most
$\sum_{k>2R}4^{-k}$ to the sum of absolute deviations of the
factors from one. For $k\le2R$,
$\log(1+(R/k)^{2k})\le\log 2+2R$. Hence the products converge
locally uniformly with moduli at most $\exp(6(1+R^2))$.
Since $2^{-t^2}\le1/t!$, the series converges locally uniformly
and $|B(s)|\le\exp(10(1+R^2))$. Each coefficient uses only
finitely many factors and stages, with indices bounded by its degree.
Cauchy's estimates on larger disks supply effective tails. The
same properties pass to $L_e$ by composition, as both exponential
arguments in $\exp(1-\exp T)$ vanish at $T=0$.

The only positive zeros of $I$ are the odd integers and they are
simple. At a positive integer $j$ every term of $A(j)$ vanishes
except the unique one indexed by $j_t=j$, if present, which is
nonzero. Thus at $T=2n+1$ the second square vanishes precisely
when $n\notin W_e$. The simple zero of $I$ and nonnegativity of
both squares give multiplicity two.
\end{proof}

\begin{corollary}\label[corollary]{cor:punctured}
Both local hardness results of \cref{thm:smooth} hold for fields
real analytic on $\R^2\setminus\{0\}$ if one allows the additional
fixed entire function of \cref{lem:interpolation}. They still hold
in every Gevrey class of order greater than one.
\end{corollary}
\begin{proof}
Use $\dot z=Jz\pm L_e(|z|^{-2})z$ off zero. The positive real
profile is bounded. For $T=|z|^{-2}$, on a complex polydisk of
radius $c(1+T)^{-L}$ as in \cref{lem:small-disk}, the complexified
$T$ varies by at most $1/4$. The two squares have moduli bounded
by $\exp(C_e(1+T)^2)$ and the exponential factor by
$C\exp(-c'\exp T)$. The product satisfies \cref{lem:gevrey}.
The zero extension of the perturbation is effective and flat.
The proof with invariant circles now applies with radii
$1/\sqrt{2n+1}$ for the missing inputs.
\end{proof}

The function $B$ is specified by an infinite series. We have not
obtained this corollary with only arithmetic, sine and exponential
regular off zero. In \cref{thm:inversion} those elementary operations
already suffice at the second level.

\section{Trajectories with a limiting direction}\label{sec:resolution}

An orbit emerging from zero rules out Lyapunov stability. For an
analytic field, one can decide whether such an orbit exists with a
limiting direction. We first prove this local result. We then show
why the direction condition suffices when attraction is known.

\begin{definition}\label[definition]{def:characteristic}
At a singular point, taken as zero in local coordinates, an
\emph{outgoing characteristic trajectory} is a nonconstant solution
$z$ such that
\[
  \lim_{t\to-\infty}z(t)=0,\qquad
  \lim_{t\to-\infty}\frac{z(t)}{|z(t)|}\quad\text{exists}.
\]
An \emph{incoming characteristic trajectory} satisfies the same
conditions as $t\to+\infty$. These properties are invariant under
local diffeomorphisms fixing zero.
\end{definition}

\begin{theorem}\label{thm:characteristic}
Let $F$ be real analytic near an isolated real equilibrium at zero.
Suppose an algorithm supplies each Taylor coefficient of $F$ at
zero as an exact real algebraic number. The existence of an outgoing
characteristic trajectory and the existence of an incoming one are
both decidable. Each test uses only finitely many Taylor coefficients
of the given field.
\end{theorem}

\subsection{Reduction to finitely many local tests}

We recall the geometric reduction and give its effective version.
A point blow-up replaces a point by the projective line of directions
at that point. In centered coordinates its two maps are
\[
 (u,v)\longmapsto (u,uv),\qquad
 (u,v)\longmapsto (uv,v).
\]
In a composition $\pi$ of blow-ups over zero, the preimage $E$ of
zero is the \emph{exceptional divisor}. Locally it is one smooth
curve, or two smooth curves meeting transversally at a \emph{corner}.
The \emph{strict transform} of a curve through zero is the closure of
its lift away from zero. We always blow up zero at least once.

In a chart write
\begin{equation}\label{eq:lift-numerator}
 M=\operatorname{adj}(D\pi)(F\circ\pi),\qquad M=C V.
\end{equation}
Here $C$ collects common factors of the components, so that $V$
describes the lifted foliation. Off the zero and exceptional sets,
\[
 D\pi\,V=\frac{\det D\pi}{C}F\circ\pi .
\]
We orient $V$ by multiplying it by the sign of $\det D\pi/C$ on
the side under consideration. This leaves only a positive change
of speed. Signs must be taken separately on the two sides of a
smooth branch and in each quadrant at a corner.

Call a point of $E$ \emph{adapted} if it has one of the following
local descriptions \cite[Definitions~1 and~2]{Cano1998}.
\begin{enumerate}
\item $V$ is regular and there are coordinates in which the
leaves are $x=\mathrm{constant}$ and $E$ is contained in $xy=0$.
Thus a single branch is invariant or transverse. At a regular
corner one branch is invariant and the other is transverse.
\item $V$ vanishes at the point, every incident branch is invariant,
and the eigenvalues $\lambda,\mu$ of $DV$ are distinct with
$\mu\ne0$ and $\lambda/\mu\notin\Q_{>0}$ after ordering.
One eigenvalue may vanish.
\end{enumerate}
At a singular point the two eigenvalues are real since a branch
gives an invariant tangent line. The regular description can be
checked by invariance and transversality, using a flow box to
straighten a transverse branch together with the foliation.

\begin{lemma}\label[lemma]{lem:effective-resolution}
Under the assumptions of \cref{thm:characteristic} one can construct
a finite sequence of point blow-ups for which $C$ in
\eqref{eq:lift-numerator} can be taken to be a monomial in the
exceptional coordinates and every real point of $E$ is adapted.
The procedure computes the incident time signs, the exceptional
arcs and corners, the singular points on them and arbitrary finite
jets of $V$ at algebraic points of $E$.
\end{lemma}

\begin{proof}
We separate the resolution of the zeros from the resolution of
the foliation. This permits computations directly with the given
coefficients even when the complex zero of the field is nonisolated.

\emph{Resolving the zeros.}
Put $H=F_1^2+F_2^2$. After a blow-up divide $H\circ\pi$ by the
maximal powers of the exceptional coordinates. Blow up each real
point of $E$ where the remaining factor vanishes, repeating this
test on the new curves.

To see termination, apply embedded resolution to the reduced
complex plane curve of $H$ \cite[embedded resolution theorem,
p.~16 of the preprint]{Teissier1995}. One may take a common
refinement with its complex conjugate by taking the union of the
two finite trees of centers. Blowing up a point of a normal
crossings curve preserves normal crossings. In a resolved tree
the strict transform is smooth and meets $E$ transversally away
from corners. A real intersection would give a real arc off $E$
by conjugation and the implicit function theorem. This contradicts
real isolation. Thus a finite tree with no real residual zeros
exists. A residual zero at a real point cannot disappear under
modifications centered elsewhere. Every such point must therefore
be blown up in a successful continuation. Distinct centers commute,
so our procedure terminates within a finite successful tree.

Near the real divisor, $H\circ\pi$ is now an exceptional monomial
times a unit, that is, a nonvanishing analytic factor. The determinant
of $D\pi$ has the same form by the chart formulas. Consequently,
after maximal exceptional division in \eqref{eq:lift-numerator}
the lifted components have no common analytic curve factor.
Indeed, a nonexceptional common factor would divide both components
of $F\circ\pi$ away from $E$, and its complex curve would have to
lie in the zero set of $H\circ\pi$. This reasoning also applies
after all further blow-ups.

\emph{Resolving the foliation.}
We use the two-dimensional reduction theorem in the adapted form
of \cite[Theorem~3]{Cano1998}. For existence only, remove a common
factor from the two original germs in the factorial ring of
convergent power series. The resulting foliation admits a finite
tree making every point of the exceptional divisor adapted.
Further point blow-ups preserve this property. At an adapted
singularity this follows from the simple singularity calculation
in \cite[p.~53]{Cano1998}. At a regular point one blows up
$dx=0$ with any incident branches among the coordinate axes.
In the chart $x=uv$ the transformed equation is $v\,du+u\,dv=0$
with a saddle at the origin, and in the other chart the foliation
is regular. This also justifies the initial blow-up when the
primitive germ is regular.

The adapted tree and the tree for $H$ have a finite common
refinement. Since \eqref{eq:lift-numerator} gives a primitive
representative after exceptional division, we can now blow up
precisely the points failing the adapted test. Each failure must
be modified in any successful continuation, just as in the first
step. This proves termination without computing a factorization
of the original analytic germs.

\emph{Computing the tests.}
The charts use polynomial maps with real algebraic coefficients.
For example, along $x=0$ in $E$, both coordinates of $\pi(x,y)$
are divisible by $x$. Hence each coefficient of $x^j$ in the
expansion of $H\circ\pi$ or $M$ is a polynomial in $y$ computable
from finitely many original coefficients. The first nonzero
coefficient gives the maximal exceptional power. At crossings the
two powers can be found separately and divided out by shifting
indices. Recentering at an algebraic slope requires only polynomial
evaluation for each transverse coefficient. This argument is
inductive, starting with the two displayed blow-up maps.

The resulting polynomial restrictions locate all residual zeros,
singularities, invariant branches and contacts of noninvariant
branches. After maximal division the restrictions cannot vanish
identically in both components. There are only finitely many
singularities and exceptional contacts to test. The eigenvalues
and the rationality of their ratio are decidable by real algebraic
arithmetic. This proves inductively that every center used by the
algorithm is algebraic. Splitting the exceptional curves at the
special points and at chart boundaries gives finitely many arcs
on which the regular tests are constant. The time signs are
obtained from the exceptional powers and the Jacobian signs in
the charts.
\end{proof}

The following observation identifies the endpoints to be tested.

\begin{lemma}\label[lemma]{lem:bounded-angle}
If a trajectory of a real analytic field tends to zero and its
lifted polar angle stays bounded, then its angle has a limit.
\end{lemma}

\begin{proof}
Otherwise the trajectory
crosses a ray strictly between its lower and upper limiting
angles in opposite directions arbitrarily close to zero. On this
ray the analytic function $xF_2-yF_1$ has constant strict sign
sufficiently near zero or vanishes identically there. The first
alternative forbids opposite crossings and the second makes the
ray locally invariant by uniqueness.
\end{proof}

An orbit with a limiting ray reaches a point on the first exceptional
curve. At any later blow-up of its endpoint the tail lies on one
side of a local line of the existing divisor. Its angle in these
coordinates stays bounded, so \cref{lem:bounded-angle} gives the next
endpoint. Conversely, a half-orbit off $E$ with an endpoint on
the final divisor projects to a limiting projective direction on
the first exceptional curve. The choice of side fixes a ray.
Uniqueness prevents arrival at the original equilibrium in finite
original time, even when the lifted endpoint is regular and is
reached in finite rescaled time.

\subsection{The signs at a resolved singularity}

At a regular point of $E$ we need only the leaf through that
point. An invariant exceptional branch contains the leaf and
precludes departure into the complement. A transverse leaf gives
an outgoing half-orbit on a given side precisely when the oriented
field points into that side. At a singularity we use the following
test. All coordinates are centered at that singularity, and a dot
denotes time for the oriented lifted field.

\begin{lemma}\label[lemma]{lem:departure}
Suppose $x=0$ is an invariant branch, the singularity is isolated,
and the equations on the side $x>0$ are
\[
  \dot x=x p(x,y),\qquad \dot y=Q(x,y),\qquad
  \alpha=p(0,0),\quad \beta=Q_y(0,0)
\]
with $p,Q$ real analytic and at least one of $\alpha,\beta$ nonzero.
\begin{enumerate}
\item There is a trajectory in $x>0$ tending to the singularity
in backward time if and only if $\alpha>0$, or $\alpha=0$ and
$p(x,\psi(x))>0$ for small positive $x$. When $\alpha=0$,
$\psi$ is the implicit solution of $Q(x,\psi(x))=0$ with
$\psi(0)=0$.
\item If also $y=0$ is invariant, write $Q=yq$. There is such a
trajectory in $x,y>0$ if and only if both $p(x,0)>0$ and
$q(0,y)>0$ for all sufficiently small $x,y>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
A negative $\alpha$ is impossible, since $(\log x)'=p$ would be
bounded above by a negative constant near the singularity.
For the zero eigenvalue case we prove that the sign on the
nullcline suffices even if an invariant center curve is not analytic.

Suppose $\alpha=0$. Since $\beta\ne0$, the implicit solution
$\psi$ exists. The analytic function $p_0(x)=p(x,\psi(x))$ has
a finite order $m\ge1$ by isolation. Put $w=(y-\psi(x))/x^m$
on $x>0$. Write $Q=(y-\psi)U$ and $p=p_0+(y-\psi)A$, where
$U(0,0)=\beta$. Then
\begin{equation}\label{eq:strip-variable}
 \dot w=(U-x\psi' A-mp)w-\psi' x^{1-m}p_0(x).
\end{equation}
The coefficient of $w$ tends to $\beta$ and the last term is
$O(x)$.

On any trajectory in question, $\log x(t)=o(|t|)$ as
$t\to-\infty$, since its time derivative tends to zero. Thus
$w$ grows at most subexponentially in backward time.
Equation~\eqref{eq:strip-variable} gives $w(t)\to0$. Indeed, for
$\beta>0$ integrate backward from a fixed sufficiently negative
time $T$. On $t\le T$ the contribution from $w(T)$ is bounded by
$e^{-\beta(T-t)/2}|w(T)|$, and the forcing contributes at most
$2/\beta$ times its supremum on $(-\infty,T]$. For $\beta<0$
integrate forward from $S<t\le T$. The contribution from $w(S)$
vanishes as $S\to-\infty$ by subexponential growth, and the same
forcing bound holds with $|\beta|$. Letting $T\to-\infty$ proves
the assertion. Hence $p=p_0+o(x^m)$ on the trajectory and its
leading sign must be positive.

For sufficiency assume $p_0$ has positive leading sign. On
$0<x\le\delta$, $|w|\le\eta$, choosing $\eta$ and then $\delta$
small gives $p\ge c x^m$ for some $c>0$. On $w=\pm\eta$ the
derivative $\dot w$ has the sign of $\beta w$. If $\beta>0$
the strip traps trajectories backward. They satisfy $x\to0$
by the lower bound on $p$, and then $y\to0$. If $\beta<0$,
start instead at $w=0$, $x=x_j\downarrow0$. The trajectories
stay in the strip until they reach $x=\delta$, which they do in
finite time by the same bound. These times tend to infinity by
continuity at the singularity. A convergent subsequence of exit
points gives a trajectory staying in the closed strip for all
negative times. It has $x>0$ by uniqueness, and again tends
to the singularity.

For $\alpha>0$ the same strip argument works with $w=y/x^\nu$.
Choose $0<\nu<1$ with $\beta-\nu\alpha\ne0$. Then
\[
 \dot w=(\beta-\nu\alpha+o(1))w+O(x^{1-\nu})
\]
by expanding $Q$ around $y=0$. The strip now has
$p\ge\alpha/2$, and the sign of $\beta-\nu\alpha$ determines
which construction to use. This proves the first assertion.

For the second, apply necessity in the first assertion to both
axes. When the normal eigenvalue is zero the corresponding
nullcline is the other axis. If both eigenvalues are positive,
a small positive quadrant in a rectangle traps trajectories
backward and both coordinates decrease to zero. Otherwise,
interchange $x,y$ so that $\alpha=0$ and $\beta>0$. The first
strip construction has $\psi=0$, and a start with $y>0$ stays
in that half-plane by invariance. This proves sufficiency.
\end{proof}

\begin{proof}[Proof of \cref{thm:characteristic}]
Apply \cref{lem:effective-resolution}. Test each regular arc,
regular corner and singular point as above, reflecting coordinates
to test each incident side. At a singularity the divided field
has an isolated zero since it is primitive. All required signs
are algebraic or are leading signs of nonzero analytic germs of
one variable. In the latter case compute coefficients successively,
using implicit differentiation when needed. Isolation guarantees
termination. By the endpoint argument following
\cref{lem:bounded-angle} these tests detect precisely the outgoing
characteristic trajectories. Apply the same procedure to $-F$
for incoming trajectories.
\end{proof}

\subsection{Pointwise attraction}

An orbit from one singularity to another need not have a limiting
ray at either end. Two elementary observations explain why
homoclinic orbits suffice to decide stability under attraction.

\begin{lemma}\label[lemma]{lem:jordan}
Let an oriented Jordan curve on the plane or sphere consist of
finitely many directed trajectories and their endpoint equilibria.
Assume the flow follows the given orientation on every regular arc.
At each vertex where the field is real analytic in a local chart,
both incident tails have limiting rays.
\end{lemma}

\begin{proof}
On any fixed ray from the vertex the angular numerator is either
identically zero locally or has constant strict sign on a short
punctured segment. In the latter case the segment meets the curve
at most once. Indeed all intersections are transverse with the
same orientation, whereas successive crossings along a segment
must alternate between the two sides of the Jordan curve. Between
any two given intersections there are only finitely many, by
compactness and transversality. In the former case a sufficiently
late tail meeting the invariant segment follows it by uniqueness.
Otherwise the tail avoids a ray, and cutting along it gives a
bounded angle. Now apply \cref{lem:bounded-angle}.
\end{proof}

\begin{lemma}\label[lemma]{lem:first-backward}
If zero is unstable, every sufficiently small closed disk centered
at zero contains a negative semiorbit through a point on its
boundary. If the field is $C^1$ there and the disk contains no
other equilibrium and no periodic orbit, it contains a nonconstant
trajectory tail tending to zero in backward time.
\end{lemma}

\begin{proof}
Take first exits of solutions starting at points tending to zero.
Such exits exist for each sufficiently small radius by instability
and continuation on compact sets. The exit times tend to infinity
by continuous dependence. A subsequence of exit points converges,
and the negative trajectory of the limit stays in the disk by
continuous dependence on each finite time interval. Under the
additional assumptions, the Poincar\'e--Bendixson theorem
\cite[Theorem~1.25]{DLA2006} gives either convergence to zero in
backward time or a connection from zero to itself in the
$\alpha$-limit set. Either alternative gives the required tail.
\end{proof}

\begin{theorem}\label{thm:attractive}
Suppose $F$ is locally Lipschitz and analytic near zero with
effective exact real algebraic Taylor coefficients there.
Suppose every trajectory starting in some neighborhood of zero
is defined for all positive time and converges to zero. Then
Lyapunov stability and local asymptotic stability coincide and are
decidable. The neighborhood need not be invariant or supplied.
If every trajectory converges to zero, the test also decides global
asymptotic stability.
\end{theorem}

\begin{proof}
The convergence assumption isolates zero and excludes periodic
orbits in a neighborhood. If stability fails, apply
\cref{lem:first-backward} inside that neighborhood. The trajectory
obtained tends to zero in both time directions by the assumption.
Its union with zero is a Jordan curve by uniqueness and convergence
at the two ends. By \cref{lem:jordan} it has an outgoing
characteristic tail. Conversely a fixed nonzero point of such a
trajectory is reached from points arbitrarily close to zero, which
violates stability. It therefore suffices to apply
\cref{thm:characteristic}.
\end{proof}

For global attraction, the relation between stability and
homoclinic trajectories also occurs in the topological
classification of Esp\'in Buend\'ia and Jim\'enez L\'opez
\cite[Proposition~3.9]{Espin2018}. Here the decision procedure
uses just the germ at zero, even if the trajectory witnessing
instability leaves the neighborhood of analyticity.

\begin{example}\label[example]{ex:coefficient}
Replacing exact coefficients by arbitrary computable reals changes
\cref{thm:attractive} even for a polynomial of degree five.
Let $a$ be supplied by approximations, put $r=|z|$, $z=(x,y)$,
and take
\[
 F_a(z)=(y^2-x^2-2r^4-a^2)z+\big(y(x^2+y^4),0\big).
\]
All forward trajectories converge to zero. Indeed for $r>0$,
\[
 \dot r/r\le y^2-x^2/2-3r^4/2-a^2
\]
by $|xy|\le r^2/2$. This gives boundedness and forward existence.
On $y=0$ convergence is immediate. Otherwise $s=x/y$ satisfies
$\dot s=x^2+y^4$. If $s$ has a finite limit, this integrable,
uniformly continuous right side tends to zero. If $s\to\infty$,
eventually $s\ge2$ and $\dot r/r\le-3r^4/2$.

For $a\ne0$ the origin is a hyperbolic sink. At $a=0$ start at
$x=0$ with arbitrarily small $y>0$. While $0\le s\le y\le1/8$
we have $x^2\le y^4$ and $\dot y\ge y^3/2$. On $s=y$ we have
$\dot s=2y^4<\dot y$. Thus the trajectory reaches $y=1/8$,
disproving stability. Deciding LS would distinguish $a=0$ from
$a\ne0$. This would decide halting by taking $a=2^{-k}$ for a
first halt at step $k$ and $a=0$ if the computation never halts.
These values admit uniform approximations by bounded simulation.
\end{example}

\section{Curves of equilibria}\label{sec:arms}

If equilibria accumulate at zero, local attraction fails. Lyapunov
stability requires a separate test. For instance, in
$\dot x=0$, $\dot y=x^2$ the origin is unstable, although no
nonconstant trajectory tends to zero in backward time. Dividing by
$x^2$ gives the upward vertical field. The vertical axis is now an
orbit, and nearby trajectories can follow any compact segment of
it. This example explains why the test must include the dynamics
of a divided field along the stationary curves themselves.

\begin{theorem}\label{thm:arms}
For rational polynomial fields of arbitrary degree and for finite
Noetherian analytic inputs as in \cref{sec:data}, one can decide
whether the origin is an isolated equilibrium. If it is nonisolated,
one can decide Lyapunov stability. For Taylor programs both tests
can be performed with the halting oracle. On these programs isolation
is c.e.-complete, even when every program represents a polynomial.
\end{theorem}

\subsection{A criterion on the complementary sectors}

We first give a geometric test. Its effective implementation will
avoid computing an analytic greatest common divisor. Assume the
analytic germ of $F$ is nonzero and write $F=hG$, where $h$ is a
greatest common divisor of the two convergent power series. Then
$G$ is regular at zero or has an isolated zero there. Indeed,
coprime planar analytic germs have no common curve branch, by
Weierstrass preparation. In a sufficiently small punctured disk
the zeros of $F$ form the zero set of $h$.

When zero is nonisolated, this punctured set is a nonempty finite
union of disjoint analytic half-branches, which we call \emph{arms}.
Each runs from zero to the outer circle and has a limiting direction.
For example, resolve the reduced curve as in
\cref{lem:effective-resolution} and parametrize the strict branches
at their intersections with $E$. Projecting gives analytic
parametrizations with first nonzero term $a t^m$,
$a\in\R^2\setminus\{0\}$, $m\ge1$. On each half-branch radius is
therefore strictly monotone near zero. The determinant of the
tangent vector and $G$ along the parametrization is analytic.
After shrinking the disk, every arm is either invariant or
transverse to $G$ throughout.

Call the connected components of the complement of the arms in
the punctured disk \emph{sectors}. On each sector $S$ set
\[
 V_S=\sgn(h|_S)\,G,\qquad F=|h|V_S\quad\text{in }S,
\]
where $\sgn(h|_S)$ denotes the constant sign. We use $V_S$ on
the whole disk, including the arms.

\begin{lemma}\label[lemma]{lem:sector}
The origin is unstable for $F$ if and only if, for some sector
$S$, there is a nonconstant half-orbit of $V_S$ emerging from
zero in $S$ or along an invariant arm bounding $S$. If $V_S$
is regular at zero, allow a finite past endpoint there.
In either case the half-orbit can be taken with a limiting ray.
\end{lemma}

\begin{proof}
For an interior half-orbit, follow compact segments with starting
points tending to zero and one fixed nonzero endpoint. Each
segment takes finite original time since $|h|$ has a positive
minimum on it. For a half-orbit along an invariant arm, use the
same segments but approximate each by a segment inside $S$.
Indeed, a sufficiently small neighborhood of a given compact
segment misses zero and the other arms. Continuous dependence
keeps a nearby trajectory in this neighborhood for the finite
duration of the segment, and uniqueness keeps it on the chosen
side of the invariant arm. The interior starts can thus be taken
tending to zero with endpoints bounded away from zero. This
proves instability in both cases.

Conversely suppose that zero is unstable. Take first exits from a
smaller closed disk by trajectories starting at points tending to
zero. These segments start off the arms, and uniqueness prevents
them from meeting any arm. Pass to a subsequence in one sector
$S$ with converging exit points and parametrize the segments by
$V_S$. If the elapsed times have a finite limit, continuous
dependence gives a trajectory from zero to the limiting exit
point in the sector closure. This requires $V_S(0)\ne0$.
Otherwise take a subsequence with elapsed times tending to
infinity. The limiting exit point has a full backward semiorbit
in the smaller disk and in the closure of $S$.

No interior point of a limiting arc can be a transverse crossing
of an arm. Such a crossing would persist on the approximating
segments. The same holds for any trajectory in the backward
limit set by taking finite segments of time translates. Meeting
an invariant arm forces a trajectory to follow it locally.
In particular the backward limit set cannot contain a periodic
orbit. By the index theorem a periodic orbit of $V_S$ would
surround zero, the only possible equilibrium in the disk. It
would then intersect an arm running out of the disk, which
neither a transverse nor an invariant arm permits. By
Poincar\'e--Bendixson a backward trapped trajectory is therefore
impossible if $V_S$ is regular throughout the disk. In the
singular case it tends to zero backward or its backward limit
set contains a connection from zero to itself.

Thus we have an outgoing tail, either along an invariant arm or
inside $S$. In the interior its lifted angle is bounded. Indeed,
cut along a single arm, whose angle is a continuous function of
radius with a finite limit. The difference of the two lifted
angles stays between successive multiples of $2\pi$. Apply
\cref{lem:bounded-angle} to obtain a limiting ray. The boundary
case already has a limiting ray by the parametrization of the arm.
\end{proof}

\subsection{Testing an analytic identity along a branch}

The main computational issue is distinguishing a repeated branch
of a zero curve from several branches with high order of contact.
For polynomial data one can use real algebraic computations. We
give a single proof that also applies to the finite analytic
formulas. In a Noetherian chain, lift differentiation to polynomial
derivations of the ring in the coordinates and the formal generator
variables. Evaluation on the chain intertwines these derivations
with partial differentiation.

Identity of an ordinary analytic germ in the chain is decidable.
Start with its representing polynomial and successively adjoin
the two derivatives of each current generator to the generated
ideal. Polynomial ideal membership detects stabilization, which
occurs by the ascending chain condition. The final ideal contains
all iterated derivatives by the product rule. Its generators are
iterated derivatives, so evaluating them at the lifted initial
point decides whether the Taylor series vanishes
\cite[Section~5]{Boreale2019}.

Exceptional division may take a function outside the given
chain. The next test works with the numerator, even when its
gradient vanishes at the origin.

\begin{lemma}\label[lemma]{lem:implicit-identity}
Let $A,B$ belong to a finite Noetherian chain with exact algebraic
data. Suppose $A=x^a P$ for a known integer $a\ge0$ and an
analytic germ $P$ with $P(0,0)=0$ and $P_y(0,0)\ne0$.
Let $\psi(0)=0$ and $P(x,\psi(x))=0$. It is decidable whether
$B(x,\psi(x))$ vanishes identically.
\end{lemma}

\begin{proof}
The coefficients of $P$ are obtained by shifting indices, and those
of $\psi$ by implicit differentiation. Use the polynomial derivation
$D=A_y\partial_x-A_x\partial_y$ on the lifted ring. By ascending
ideal stabilization, find a relation
\[
 \sum_{i=0}^{m} c_i D^i B=0,\qquad c_m=1 ,
\]
with $c_i$ in this ring. Indeed one tests membership of $D^m B$
in the ideal of the earlier iterates, retaining the coefficients
of a representation. If $m=0$ the claim follows immediately.

On the graph of $\psi$, $D$ acts as $x^a u(x)\,d/dx$ with
$u=P_y(x,\psi(x))$ a unit. Suppose the restriction of $B$ has
finite order $K\ge m$ with leading coefficient $b_K$.
The restriction of $D^iB$ has order $K+i(a-1)$ and leading
coefficient
\[
 b_K u(0)^i\prod_{j=0}^{i-1}\big(K+j(a-1)\big)
\]
for $0\le i\le m$, as follows by induction. Let $\nu_i$ be
the order of $c_i$ on this graph, possibly infinite. The minimum
of $\nu_i+i(a-1)$ is at most $m(a-1)$ since $c_m=1$.
Consequently one can find the minimizing indices and the
corresponding leading coefficients $d_i$ by computing each
restriction through order $(m-i)(a-1)$, discarding indices with
negative cutoff. For the set $I$ of minimizing indices,
cancellation at the lowest order requires
\[
 \sum_{i\in I} d_i u(0)^i
       \prod_{j=0}^{i-1}\big(K+j(a-1)\big)=0 .
\]
This polynomial in $K$ is nonzero because its summands have
distinct degrees and nonzero leading coefficients. An effective
root bound together with $m$ thus bounds every possible finite
order of $B$ on the graph. Compute through that order to decide
the identity.
\end{proof}

Another proof uses the multiplicity estimate of Binyamini and
Novikov \cite[Theorem~1]{Binyamini2015}. If the restriction has
positive finite order $K$, the complex equations $A=0$,
$B=\epsilon$ have $K$ isolated solutions counted with multiplicity
on the graph off $x=0$ tending to zero for small generic
$\epsilon$. Their theorem bounds this number effectively, even
if the limiting equations share an exceptional factor.

\subsection{Resolution with the stationary curves retained}

\begin{proof}[Proof of \cref{thm:arms}]
We describe the decision procedure first for finite analytic inputs,
including polynomials. Test whether the field vanishes identically
as a germ. If so, the equilibrium is nonisolated and Lyapunov stable.
Otherwise we proceed in three steps.

\emph{Locating the arms.}
Use the construction of \cref{lem:effective-resolution} for
$H=F_1^2+F_2^2$, with one change. A zero of the remaining factor
at a corner still calls for a blow-up. At a zero on a single
exceptional component $x=0$, write
\[
 N=H\circ\pi=x^a R,\qquad
 m=\operatorname{ord}_{y=0}R(0,y).
\]
The maximal exceptional division ensures $1\le m<\infty$.
The numerator $N$ belongs to an effective Noetherian chain
by polynomial substitution in the original chain and the chain
rule. Its lifted initial values are algebraic because the chart
origin maps to the original origin.
Apply \cref{lem:implicit-identity} with $A=\partial_y^{m-1}N$.
This gives the graph of the zero of $\partial_y^{m-1}R$ and
allows us to test
\begin{equation}\label{eq:mark}
 (\partial_y^j N)(x,\psi(x))\equiv0,\qquad 0\le j<m .
\end{equation}
If any test fails, blow up again. If all hold, Taylor expansion
in $y-\psi(x)$ gives
\[
 R(x,y)=(y-\psi(x))^m U(x,y),\qquad U(0,0)\ne0.
\]
Mark this intersection with the smooth strict branch $y=\psi(x)$.
The branch is transverse to $E$.

Embedded resolution of the reduced complex curve of $H$
gives a finite tree with all real residual zeros of this form.
Indeed the strict branches are separated there, and any
intersection at a real point has a single conjugation-invariant
branch transverse to one exceptional component. Thus the same
termination argument as in \cref{lem:effective-resolution}
applies. The marks detect all real arms, since the blow-ups
are proper over a small closed disk and invertible off $E$.
In particular, there are no marks exactly when zero is isolated.

\emph{Orienting the divided field.}
Near each mark $m=2k$ is even. Along the real graph off $E$,
the common order of the two components of $F\circ\pi$ in the
transverse variable $y-\psi(x)$ is exactly $k$, by the sum of
squares. The same divisibility holds at the mark by analyticity.
Off $E$ the Jacobian of $\pi$ is invertible, so the vector $M$
in \eqref{eq:lift-numerator} likewise has common order $k$ along
the arm. In addition to the exceptional powers, divide $M$ by
$(y-\psi(x))^k$ near the mark. These divisions give a primitive
field. Any remaining common curve factor would either be
exceptional or give another strict branch of $H\circ\pi$.

All needed jets can be computed by Taylor division in the
straightened coordinate. Restore the sign of $\det D\pi/C$
in each incident sector as before, including the sign of the
marked factor. This gives the orientation of the lifted $V_S$.
On the mark's strict branch take the continuation of this
orientation from the sector being tested. To see why, write
$F=hG$ as in \cref{lem:sector}. Off $E$ near that branch, $h\circ\pi$
is a unit times $(y-\psi(x))^k$ since $G$ is regular there. The
primitive lift thus projects to a nonvanishing scalar multiple
of $G$ even on the branch.

Use the adapted reduction of \cref{lem:effective-resolution}
for this primitive foliation. The already separated strict
branches stay smooth and transverse to $E$ away from corners
when their intersections are blown up. To retain polynomial
chart maps $\pi$, use ordinary blow-ups in the original chart
coordinates. A straightening $y\mapsto y-\psi(x)$ is needed
only for local analysis and jet computations. At each new
mark the same graph description follows from \eqref{eq:mark}.
In particular we can decide whether the marked branch is
invariant. The precise identity to test is
\begin{equation}\label{eq:mark-tangency}
 \big(A_x\,\partial_y^k M_1+
      A_y\,\partial_y^k M_2\big)(x,\psi(x))\equiv0.
\end{equation}
Along the graph off $E$, $\nabla A$ is a nonzero normal and
$\partial_y^k M$ is a nonzero multiple of the primitive field.
The numerator in \eqref{eq:mark-tangency} belongs to the chain,
so \cref{lem:implicit-identity} applies. The calculation requires
no chain for a quotient singularly presented at the mark.

\emph{Testing the marked points.}
Away from the marks use the regular and singular tests in
\cref{sec:resolution}. At a mark straighten the exceptional
branch to $x=0$ and the strict branch to $y=0$. Reflect
coordinates to test $x,y>0$, and let $(P,Q)$ denote the oriented
primitive field there.

At a regular point with $E$ invariant, the leaf through the mark
lies in $E$, so there is no departure. If $E$ is transverse,
require $P(0,0)>0$. The leaf through the point then obeys
$dy/dx=Q/P$. If $Q(x,0)$ vanishes identically the leaf is the
marked arm and counts by \cref{lem:sector}. Otherwise its $y$
coordinate for small $x>0$ has the leading sign of $Q(x,0)/P(x,0)$.
Indeed if this ratio starts with $c x^\ell$, the leaf starts
with $c x^{\ell+1}/(\ell+1)$ by the differential equation.
Count the leaf if this sign is positive.

At a singular point $E$ is invariant. If the marked branch is
not invariant, let $\ell=\operatorname{ord}_0 Q(x,0)<\infty$.
Blow up at this point. In coordinates $y=xv$ the lifted field
is
\[
  \dot x=P(x,xv),\qquad
  \dot v=\big(Q(x,xv)-vP(x,xv)\big)/x .
\]
The same local calculation applies if the actual chart uses
the original unstraightened branch, by lifting the analytic
coordinate change. The singularity is simple, so the new
exceptional curve is invariant and the displayed field has
no extra exceptional factor. In fact the linear part has
distinct eigenvalues, so the restriction of the second component
to $x=0$ is not identically zero in $v$. Along the new marked
branch $v=0$ the contact order drops by one. After finitely many
such steps the marked point is regular. All new unmarked points
are treated by the earlier tests.

Finally suppose the marked branch is invariant at a singular
point. Write $P=xp$, $Q=yq$. A departure counted by
\cref{lem:sector} exists on the tested side exactly when
$p(x,0)>0$ for small positive $x$. The boundary trajectory
itself proves sufficiency. For necessity an interior departure
requires the same sign by \cref{lem:departure}, and the axis
cannot be identically singular after primitive division. In
particular, the sign of $q(0,y)$ does not enter this test.

These tests exhaust the possibilities. The limiting ray from
\cref{lem:sector} gives an endpoint on the final divisor as in
\cref{sec:resolution}, also for an invariant boundary arc.
Conversely a counted departure projects to a half-orbit of
$V_S$ in the sector or its invariant boundary, with a finite
past endpoint possible when $G$ is regular at zero.

\emph{Taylor programs.}
With exact Taylor programs the identity of a computable series
is decidable with the halting oracle by searching for a nonzero
coefficient. Use this for the initial identity and for the
restrictions in \cref{eq:mark,eq:mark-tangency}. Each such
series has ordinarily computable coefficients once the finite
chart and its previous finite choices are fixed. In particular,
implicit differentiation, composition at zero and shifting
indices do not require an oracle. Thus all calls are to the
same halting oracle.

Isolation itself is c.e. Run just the first step of
\cref{lem:effective-resolution}, blowing up every real residual
zero, with no test for marked branches. If the initial germ
vanishes identically the search for a first nonzero term never
ends. Otherwise termination with no residual zero is equivalent
to isolation by that lemma and properness. For hardness start
with $(x,0)$ and replace the second component by
$y^{2j+1}/(2j+1)!$ if a given machine first halts at step $j$.
Each coefficient requires only bounded simulation and the
exponential series gives a uniform tail bound. The equilibrium
is isolated exactly in the halting case.
\end{proof}

\section{Local stability and the direction of return}\label{sec:returns}

The characteristic trajectories and the curves of equilibria account
for all but one local configuration. We call an isolated equilibrium
\emph{monodromic} if it has neither an incoming nor an outgoing
characteristic trajectory. We shall see that every sufficiently close
nonstationary trajectory then makes a full turn. The two local
questions depend on the direction of the radial displacement after
such a turn.

\begin{theorem}\label{thm:local}
Consider rational polynomial fields of arbitrary degree, or finite
Noetherian analytic inputs with exact algebraic data. In each class
the following statements hold.
\begin{enumerate}
\item Off the monodromic case both local stability questions are
decidable. On the whole class each reduces to the other by a
computable procedure using at most one query.
\item Both questions are limit computable. For polynomial fields
of degree at most $d$, one can arrange that the pair of answers
changes at most $1+B(d)$ times, where $B(d)$ is any uniform upper
bound on the number of limit cycles of such a field.
\end{enumerate}
For analytic germs at zero, both questions are limit computable
from a program that gives the real algebraic Taylor coefficients
exactly. The series are promised to converge to the field near
zero. Neither a radius of convergence nor tail bounds need be supplied.
\end{theorem}

The reductions use no finiteness theorem on limit cycles. For
limit computability in the polynomial case it suffices that each
field has finitely many isolated periodic orbits. Only the bound
on revisions uses uniform finiteness. For analytic fields we give
the additional argument in \cref{app:passages}.

\subsection{When a characteristic trajectory exists}

\begin{lemma}\label[lemma]{lem:characteristic-outcome}
Let zero be an isolated equilibrium of a real analytic planar field.
An outgoing characteristic trajectory implies instability.
An incoming characteristic trajectory in the absence of an
outgoing one implies local asymptotic stability.
\end{lemma}

\begin{proof}
Starting arbitrarily far back on an outgoing trajectory violates
Lyapunov stability. For the second assertion, fix a tail of an
incoming characteristic trajectory. No periodic orbit lies in a
sufficiently small disk about zero. By the index theorem any such
orbit would surround zero and would have to intersect the incoming
arc from outside the disk.

We claim that any trajectory tending to zero in backward time has
a limiting ray. Take a narrow open cone about the limiting ray of
the incoming arc and shorten the arc to lie in this cone. An
unbounded lifted angle on a backward tail would give a segment
arbitrarily close to zero crossing the cone from one side to the
other within its closure. Enclose the segment strictly between two
circles centered at zero, with the larger circle inside the starting
radius of the incoming arc. The arc has a subarc joining the two
circles in the cone. Take its last hit of the outer circle before
its first subsequent hit of the inner one. The two crossings of this
closed annular sector must intersect. This contradicts uniqueness,
also when the two tails belong to the same trajectory, since one
can take disjoint tails of a nonperiodic orbit.

Hence the lifted angle is bounded, so \cref{lem:bounded-angle}
proves the claim.

If stability failed, \cref{lem:first-backward} applied in a small
disk without periodic orbits would give a nonconstant trajectory
tending to zero in backward time. By the claim this would be an
outgoing characteristic trajectory, a contradiction. Stability traps
all sufficiently close starts in a small disk without periodic orbits.
Their forward limit sets must contain zero by Poincar\'e--Bendixson,
and stability then gives convergence.
\end{proof}

\subsection{Computing a return on a connected interval}

We call zero a \emph{center} if a punctured neighborhood is
foliated by periodic orbits surrounding zero and shrinking to it.
The domain of the return matters for a center. A displacement observed
outside its period annulus could otherwise lead to a wrong conclusion
about its germ.

\begin{lemma}\label[lemma]{lem:return-interval}
For a monodromic analytic equilibrium with effective exact algebraic
Taylor data and effective tails, one can find a transverse ray with
unit direction $v$ and a rational $a>0$ such that the first return
from $rv$ is $P(r)v$ for $0<r<a$. The map $P$ is strictly increasing,
analytic and computable on $(0,a)$. The entire return arcs tend
uniformly to zero as $r\downarrow0$. The same shrinking property
holds up to the first hit from arbitrary nearby nonzero points,
in either time direction.
\end{lemma}

\begin{proof}
Find a closed disk in the analytic domain with no other equilibrium.
For clarity, one search uses the degree-$m$ Taylor polynomial $T_m$
and a computable remainder bound $C_m|z|^{m+1}$ on a smaller fixed
disk. Try successive orders and rational radii, testing
$|T_m(z)|>C_m|z|^{m+1}$ throughout the punctured disk by real
quantifier elimination, with $C_m$ rounded up to a rational bound.
For some $c,\nu>0$ we have $|F(z)|\ge c|z|^\nu$ near zero.
Indeed, in the charts of \cref{lem:effective-resolution},
$|F\circ\pi|^2$ is an exceptional monomial times a unit, and both
coordinates of $\pi$ are divisible by the product of the incident
exceptional coordinates. Taking the largest monomial exponent in
a finite cover of the compact divisor gives the required power bound.
Any $m+1>\nu$ works on a sufficiently small disk.

Choose a rational unit vector $v$ for which the angular numerator
$xF_2-yF_1$ has a nonzero Taylor coefficient on the ray. Such a
direction exists by density, since an identically vanishing numerator
would make every ray invariant and give characteristic trajectories.
Search the coefficients in parallel, and use the first nonzero term
on the chosen ray and the tail bound to shrink the disk until the
punctured ray is transverse, including at the outer circle. Orient the
angular coordinate so all crossings there are positive.

No nonconstant semiorbit can stay in the disk and avoid the ray
forever. A regular limit point on the ray would force crossings by
transversality, using a slight extension of the section at the outer
circle. A periodic orbit in the disk would surround zero and cross
the ray. The remaining Poincar\'e--Bendixson alternatives give either
convergence to zero or a connection tending to zero in the limit set.
A tail avoiding the ray has bounded lifted angle, hence a limiting
ray by \cref{lem:bounded-angle}.
This contradicts monodromy. The argument works in both time directions.

If points tending to zero reached the outer circle before their first
positive hit of the ray, a limit of first exit points would have a
backward trajectory trapped in the disk. At strictly negative times
this trajectory avoids the ray, since any transverse crossing would
persist on the approximating segments. This is impossible by the
preceding paragraph. Applying the argument on every smaller disk
proves existence and shrinking of the first-hit arcs, including
returns from the ray itself. Reversal gives the other time direction.

Search for one positive rational $a$ with a return arc strictly
inside the disk. Finite-time enclosures certify departure and arrival
in short transverse time windows, with strict opposite side tests
bracketing the arrival, and avoidance of the closed slit between
these windows. Such certificates exist by compactness and
transversality. Refining the arrival window computes the return point.

Cut the punctured disk along the ray. In polar coordinates the
certified arc joins $(a,0)$ to $(P(a),2\pi)$ and otherwise lies
strictly between these two angular sides. It is simple, since a
repeated interior point would already give an earlier return by
uniqueness. This crosscut separates every smaller start on the first
side from the outer circle. No such trajectory can cross the arc,
and none can stay in the disk indefinitely without hitting the slit.
Thus all smaller starts return. The same ordering of disjoint
crosscuts shows that $P$ is strictly increasing. Analytic dependence
and the implicit function theorem at each transverse hit give
analyticity on $(0,a)$. The enclosure procedure computes $P$
throughout this interval.
\end{proof}

\begin{corollary}\label[corollary]{cor:center-semi}
On monodromic inputs as in \cref{lem:return-interval}, the center
problem is co-c.e.
\end{corollary}
\begin{proof}
A center gives the identity germ, hence the identity on the connected
interval $(0,a)$ by analyticity. Conversely, if $P$ is the identity,
the shrinking first-hit arcs show that all sufficiently close
nonstationary points lie on periodic orbits surrounding zero.
Nonidentity is witnessed by a strict displacement at a rational
point, which can be found by approximation.
\end{proof}

\subsection{Decision reductions and eventual answers}

\begin{proof}[Proof of \cref{thm:local}]
First apply \cref{thm:arms} to test isolation and settle both
questions in the nonisolated case. For Taylor programs this step
can use $0'$. At an isolated equilibrium apply
\cref{thm:characteristic,lem:characteristic-outcome}. The remaining
case is monodromic. We claim that
\begin{align}
 \LS(F)&\iff P(r)\le r\quad\text{for arbitrarily small }r>0,
       \label{eq:return-ls}\\
 \LAS(F)&\iff P(r)<r\quad\text{for all sufficiently small }r>0.
       \label{eq:return-las}
\end{align}
Here the parameters are restricted to the interval of
\cref{lem:return-interval}. If $P(r)\le r$, monotonicity keeps
every smaller iterate in $(0,r]$. The shrinking of full and partial
turns gives stability when such $r$ exist arbitrarily close to zero.
If $P(s)>s$ on $(0,b]$ for some $b<a$, iterations from every point
of $(0,b)$ must exceed $b$, since a bounded increasing sequence
remaining in that interval would have a positive fixed limit.
This proves \eqref{eq:return-ls}. Strict inward displacement
throughout a punctured interval makes the iterates decrease to zero,
giving \eqref{eq:return-las} in one direction. Conversely, LAS
excludes fixed points near zero, so continuity and
\eqref{eq:return-ls} force strict inward displacement there.
In using iterates, the successive hit times cannot accumulate in
finite time. The arcs stay in a compact disk, crossings are
transverse off zero, and uniqueness excludes reaching zero in
finite time.

The return germ of $-F$ is $P^{-1}$. Consequently on this remaining
class
\[
 \LS(F)\iff\neg\LAS(-F),\qquad
 \LAS(F)\iff\neg\LS(-F).
\]
Negating the field preserves both finite input classes. This proves
the first assertion.

For the second assertion use finiteness of the number of isolated
periodic orbits for polynomials
\cite[Theorem~A]{Gerko2026}, and the local nonaccumulation result
of \cref{prop:analytic-passages} for general analytic fields.
Either $P$ is the identity or $P(r)-r$ has a constant strict sign
sufficiently close to zero. Indeed, in the nonidentity case every
positive zero is isolated by analyticity and yields a limit cycle.
A short section and flow boxes around the periodic orbit give an
isolating neighborhood, since the increasing local return has no
higher periods. Distinct fixed points give distinct cycles by the
first-return property. Infinitely many zeros accumulating at zero
would give isolated cycles shrinking to zero.

Run approximations to
\[
  P\big(a/(j+1)\big)-a/(j+1),\qquad j=1,2,\ldots,
\]
in parallel. Until a strict sign has been certified, guess that
zero is a center, so LS holds and LAS fails. Then use the largest
index with a certified strict sign. A negative sign predicts both
properties and a positive sign predicts neither. In the identity
case the initial guess remains correct. Otherwise all sufficiently
large indices have the correct strict sign and the selected indices
tend to infinity. For polynomials, each switch between strict signs
requires a distinct intervening limit cycle by continuity, since the
selected radii decrease at switches. Allowing one change from the
initial guess gives the bound $1+B(d)$. In the decidable branches of
the procedure, one can simply keep the initial guess until the
decision is reached.

Suppose now that only the coefficient program is given. Search for
integers $M,R\ge1$ such that $|a_\alpha|\le M R^{|\alpha|}$ for
every Taylor coefficient in both components. For each pair we can
search for a violation by exact comparison, so $0'$ decides whether
the bound holds. Analyticity guarantees that some pair works.
On the closed polydisk of radius
$1/(2R)$ the terms of total degree $n$ in each component have
absolute sum at most $M(n+1)2^{-n}$. Thus $M$ and $R$ give
computable tail bounds. The sum agrees with the field near zero,
which suffices for both local questions.

Once the bounds are fixed, the monodromic procedure makes its
predictions without an oracle. By the limit lemma
\cite[Theorem~16.13]{Marks2024}, we can therefore compute their
eventual values with $0'$. The same oracle suffices to find the
bounds and perform the preliminary tests. Applying the limit lemma
again gives a limit procedure for both questions on all valid inputs.
\end{proof}

\begin{remark}\label[remark]{rem:hilbert}
Let $H(d)$ be the Hilbert number, the maximum number of limit
cycles of a real planar polynomial field of degree at most $d$.
The uniform finiteness theorem gives $H(d)<\infty$
\cite[Theorem~1.1]{OpenAI2026Uniform}
(see also \cite[Theorem~A]{Gerko2026}). In fact the
bound $1+H(d)$ in \cref{thm:local} can be replaced by $1+N(d)$,
where $N(d)$ is the maximum size of a nested family of limit
cycles with sign-changing return displacement in the same class.
Indeed, between two sampled radii with opposite signs the analytic
displacement has a sign-changing zero. The corresponding orbit
lies in the disk of \cref{lem:return-interval}, where zero is the
only equilibrium. By the index theorem each such orbit surrounds
zero. Since distinct orbits are disjoint, their interiors are
ordered by inclusion. This proves the bound with $N(d)$. The procedure
needs neither number, and even a known upper bound on revisions
gives no general rule for recognizing the last one.
\end{remark}

\subsection{The special case of a linear rotation}

With a linear rotation the return is analytic even at zero. In this
case one can identify the remaining decision problem more precisely.

\begin{proposition}\label[proposition]{prop:linear-center}
Suppose $DF(0)=J$, where $J(x,y)=(-y,x)$, and $F$ is analytic
with effective exact algebraic Taylor coefficients. Nonstability and
local asymptotic stability are c.e. On each of the finite input
classes of \cref{thm:local} restricted to this linear part, each
local decision problem is Turing equivalent to recognizing a center.
\end{proposition}

\begin{proof}
The angular velocity is $1+O(r)$, so dividing radial velocity by
angular velocity gives
\[
  \frac{dr}{d\theta}=\sum_{j\ge2} f_j(\theta)r^j
\]
with effective trigonometric polynomials $f_j$ over the real
algebraic numbers. This equation is analytic around $r=0$ over a full
turn. Its solution with initial value $s$ takes the form
$r(\theta,s)=s+\sum_{j\ge2}u_j(\theta)s^j$, with $u_j(0)=0$.
As long as all earlier return coefficients vanish, $u_j'$ is a
trigonometric polynomial obtained by substitution. Its constant
Fourier coefficient has the sign of $u_j(2\pi)$, which is $2\pi$
times that coefficient. If the coefficient vanishes, integration
again gives a trigonometric polynomial with algebraic coefficients.
This proves the recursion by induction. The first nonzero mean
decides between attraction and repulsion by
\eqref{eq:return-ls}--\eqref{eq:return-las}. If there is none,
analyticity gives a center. Thus each strict alternative is c.e.,
and a center test makes both decisions terminate.

Conversely, let $S(x,y)=(x,-y)$. The field $-SF(Sz)$ has the same
linear part $J$ and exchanges attraction and repulsion. The two
fields are both stable exactly at a center, and neither is locally
asymptotically stable exactly at a center.
\end{proof}

For a fixed polynomial degree one obtains a nonuniform finite
cutoff in this recursion. Compute each mean symbolically and subtract
it before integrating, so the recursion continues as a polynomial
calculation in the coefficients even after a nonzero mean. Up to
the first such mean it agrees with the true test. The ideal of all
means in the coefficient ring is generated by a finite prefix by
Noetherianity. The same argument works for a fixed Noetherian
chain format with finitely many coefficient and initial-value
parameters, since differentiation makes each jet polynomial in these
parameters. These arguments do not compute a cutoff as the degree or
format varies. For related center conditions and a limitation of a
proposed uniform procedure, see \cite{Villanueva2026}
and \cite[p.~3]{Garcia2026}.

\section{The information carried by a Taylor program}\label{sec:series}

The preceding local upper bound does not require a finite expression.
Its sharpness depends on how one obtains the Taylor coefficients.
A program may supply each coefficient exactly and still leave
undecided whether any higher term will occur.

\begin{theorem}\label{thm:series}
For entire fields given by Taylor programs with rational coefficients
and effective tails, LS and LAS each have Turing degree $0'$. Already
with linear part $J$, LS is co-c.e.-complete and LAS is c.e.-complete.
For these programs GAS is $\Pi^0_2$-complete.
\end{theorem}

\begin{proof}
For the upper bounds use \cref{thm:local,prop:linear-center,thm:upper}.
In the case of $J$ the search for a first nonzero focal quantity
semidecides repulsion and attraction separately. The zero sequence
corresponds to a center. For the matching lower bounds start with
$\dot z=Jz$. If the given program first halts on its own index at
step $k\ge1$, use instead
\[
 \dot z=Jz\pm \frac{(x^2+y^2)^k}{k!}z .
\]
To produce coefficients through degree $m$ it suffices to simulate
$m$ steps. The exponential series gives uniform tail bounds on each
compact polydisk. For the plus sign LS holds exactly on nonhalting,
and for the minus sign LAS holds exactly on halting. Multiplication
by $\exp(-x^2-y^2)$ gives completeness in both time directions if
desired. Finally \cref{thm:escape} supplies the GAS lower bound.
All its sine arguments vanish at zero, so its coefficients are
rational and computable. On any larger complex polydisk one can
propagate upper bounds through the expression and apply Cauchy's
estimates.
\end{proof}

The local reduction even gives polynomial fields before the
optional time change. It does not produce their finite lists of
coefficients. The next result shows how much the lack of a degree
bound can matter to the number of changes of prediction.

\begin{proposition}\label[proposition]{prop:changes}
There is a computable family of exact rational Taylor programs,
each representing a polynomial field, such that no computable
sequence of predictions for LS on this family can both converge
correctly on every input and have a computable bound on its number
of changes as a function of the input.
\end{proposition}

\begin{proof}
First suppose that a binary stream starts with the stable
prediction and that when it first changes to unstable a bound
$m$ on all remaining changes is available. If there is no change
use the zero field. Otherwise let $t_0$ be the first change
and $t_1,\ldots,t_k$ the stages of subsequent changes,
$k\le m$. Let $\sigma_j=1$ for unstable and $-1$ for stable after
the change at $t_j$. Put $a_j=2t_j+1$, $b_j=2(m+1-j)$ and set
\begin{equation}\label{eq:change-family}
 \dot y=0,\qquad
 \dot x=\sum_{j=0}^{k}
    \frac{\sigma_j x^{a_j}y^{b_j}}{(a_j+b_j)!}.
\end{equation}
All coefficients of degree $d$ are determined by stage $d$, even if
$m$ is still unknown then. There are at most $d+1$ terms of degree
$d$ since the $x$ exponents are distinct. Hence on a complex
polydisk of radius $R$ the tail after degree $D$ is bounded by
$\sum_{d>D}(d+1)R^d/d!$.

The $x$-axis consists of equilibria. At each fixed $x=\pm\varepsilon$
the last term dominates as $y\to0$ off that axis. A final negative
sign therefore gives inward sides of arbitrarily small invariant
rectangles. A final positive sign gives instability. Indeed after
division by $y^{b_k}$ the right side at $y=0$ is positive throughout
each $[\eta,1]$ with $0<\eta<1$. The same holds at a sufficiently
small fixed nonzero $y$. Starting at $x=\eta$ one reaches $x=1$
in finite time. Thus LS agrees with the limiting prediction.

Enumerate all pairs of candidate algorithms for a prediction
and a bound. On index $e$ start with the stable prediction and wait
for the $e$th bound algorithm on $e$ to output a natural number $b$.
Then read the $e$th predictor on $e$ at successive stages in order,
adopting the complement of each binary output. Use one simulation
step at a time, retaining the current guess while waiting. Freeze
before exceeding $b+1$ changes in total. If the first change occurs,
$b$ bounds the remaining changes. Thus \eqref{eq:change-family}
gives a valid program even for a partial candidate pair. A correct
total pair would make at most $b$ changes on its own index, so the
complemented stream, including its initial default, would never
exceed the budget. Its limit would contradict that pair's answer.
\end{proof}

\subsection{Global stability with a single possible periodic orbit}

The interpolation lemma gives another distinction between
representations. Individually bounded forward trajectories do not
remove the full global difficulty for Taylor programs, even with
at most one periodic orbit.

\begin{theorem}\label{thm:one-circle}
For entire Taylor programs, GAS is $\Pi^0_2$-complete even with
angular speed one, nonincreasing radius, complete flow, a unique
equilibrium with linear part $J-I$, and at most one periodic orbit.
If present it is a semistable circle. The closed disk of radius
$1/2$ lies in the basin in every instance of the reduction.
\end{theorem}

\begin{proof}
From $e$ compute an index $f$ for a c.e.\ set with at most one
missing integer as follows. Encode a pair $(j,t)\in\N^2$ by a
computable bijection with $\N$. Test whether $t$ is the least
stage by which program $e$ has halted on all inputs less than $j$,
using stage zero for the empty set. This is decidable by bounded
simulation. Enumerate the pair if the test fails or if $e$ eventually
halts on $j$. When $W_e=\N$ every pair is enumerated. Otherwise
exactly one is omitted, namely the least missing input paired with
the first stage certifying all its predecessors.

Use $\dot z=Jz-L_f(|z|^2)z$ with \cref{lem:interpolation}.
This is an entire Taylor program of the stated kind. Its radial
velocity is nonpositive and vanishes at a positive radius only for
the omitted pair, if any. The profile is bounded on $[0,\infty)$,
so the flow is complete. The double zero of the radial velocity
attracts from outside and repels from inside. The innermost possible
circle has radius one. In the absence of a circle every forward
orbit tends to zero by the scalar radius equation. Hence GAS is
equivalent to $W_e=\N$, proving the result by \cref{thm:upper}.
\end{proof}

One can even impose a common computable global Lipschitz bound.
Replace $L_f(s)$ by $\exp(-100v^2)L_f(s)$, where $v=2^f s$.
The zeros and linear part are unchanged. For $s\ge0$ the functions
$B,B'$ at $\pm s,\pm v$ are bounded by $\exp(10(1+(v+1)^2))$
by Cauchy's estimate on unit disks. The factor $\exp(1-\exp s)$
and its derivative are bounded by one. Thus the modified profile
and $s$ times its derivative are bounded by a computable constant
times $(1+v^2)\exp(-100v^2+20(1+(v+1)^2))$, which bounds the
Jacobian uniformly after including the linear part.

Supplying an outer bound changes this conclusion. Given rational
$0<a<R$ with $\overline B_a$ in the basin and $\overline B_R$
entered by every trajectory, GAS is c.e.\ if local stability is known.
One searches for
a time sending the larger disk strictly inside the smaller one.
Even on the class of \cref{thm:one-circle} with these extra data
the problem is c.e.-complete. In the construction enumerate every
positive integer and enumerate zero only upon halting. Then the
only possible circle has radius one and every trajectory enters
the disk of radius two.

\section{The polynomial problem at zero and infinity}\label{sec:polynomial}

For the entire family of \cref{thm:escape}, deciding whether
trajectories can escape to infinity already requires the full
global test. A polynomial field has an extra local description at
infinity. We use this description to remove the uncertainty about
escape when periodic orbits are absent.

\begin{theorem}\label{thm:polynomial}
Let $F\in\Q[x,y]^2$, with no bound on the degree.
\begin{enumerate}
\item Under the promise that $F$ has no periodic orbit, GAS of zero
is decidable.
\item There is a decidable class $\mathcal C$ of rational polynomial fields on
which
\begin{equation}\label{eq:equivalence}
 F\text{ has no periodic orbit}
 \quad\Longleftrightarrow\quad
 \GAS(F)\ \lor\ \GAS(-F).
\end{equation}
Unrestricted polynomial GAS is Turing equivalent to periodic-orbit
existence on $\mathcal C$.
\item The set of all negative instances of polynomial GAS is the
union of a c.e.\ set and the set of fields with a periodic orbit.
\end{enumerate}
\end{theorem}

Here the promise excludes periodic orbits in a period annulus as
well as limit cycles. It requires no information about the other
equilibria, boundedness of solutions or the linear part. For
example, GAS is decidable if the divergence is everywhere strictly
negative. Real quantifier elimination tests this inequality and
Bendixson's criterion excludes all periodic orbits.

\subsection{Two analytic germs}

First test by real quantifier elimination that zero is the only
equilibrium. Failure rules out GAS. Otherwise write $F=\sum_{j=1}^d
F_j$ in homogeneous parts, $d\ge1$. Change the speed to obtain
\begin{equation}\label{eq:spherical}
 X(z)=(1+|z|^2)^{-d}F(z).
\end{equation}
In the second chart $w=z/|z|^2$, with $s=|w|^2$, this becomes
\begin{equation}\label{eq:spherical-infinity}
 X_\infty(w)=
 \frac{sI-2ww^\top}{(1+s)^d}\sum_{j=1}^d s^{d-j}F_j(w).
\end{equation}
Indeed the matrix $sI-2ww^\top$ is the differential of inversion
at $z$. The two charts define an analytic field on the sphere with
exactly two singularities $O$ and $N$, the origin and infinity.
In particular its flow is complete. At $N$ the denominator can be
discarded in testing directions of trajectories.

The positive change of speed preserves the oriented trajectories
off the poles and preserves GAS in the plane. To see the point
about existence, a trajectory converging to zero has compact
closure in the plane. The two time scales there have ratios bounded
above and away from zero, so both positive time intervals are
infinite. Stability transfers by the same argument in compact
neighborhoods. An original solution going to infinity in finite
time still obstructs GAS.

Define $\mathcal C$ by the unique-equilibrium test and the two
conditions
\begin{equation}\label{eq:class}
 \begin{gathered}
 \text{there is no outgoing characteristic trajectory at }O,\\
 \text{there is no incoming characteristic trajectory at }N .
 \end{gathered}
\end{equation}
This is a decidable class by \cref{thm:characteristic}, applied
at the second pole with time reversed. It contains every GAS field.
An outgoing trajectory at $O$ violates stability. An incoming
trajectory at $N$ violates global attraction or forward completeness.

\subsection{The direction of motion between the poles}

\begin{lemma}\label[lemma]{lem:poles}
Suppose $F\in\mathcal C$ has no periodic orbit. Every regular
trajectory of the spherical field has distinct poles as its two
limits, and all regular trajectories run in the same direction
between the poles. The terminal pole is Lyapunov stable.
\end{lemma}

\begin{proof}
A homoclinic trajectory together with its limiting pole is a Jordan
curve. Two trajectories in opposite directions between the poles,
together with the poles, also form a directed Jordan curve. In
both cases this follows from uniqueness and continuous extension
at the ends. By \cref{lem:jordan}, each incident tail has a limiting
direction. A homoclinic at $O$ provides a forbidden outgoing tail.
One at $N$ provides a forbidden incoming tail. A pair in opposite
directions provides both. Thus none of these configurations occurs.

We spell out the limit-set argument since an a priori bound on
the number of connections is unnecessary. By Poincar\'e--Bendixson
on the sphere with finitely many equilibria
\cite[p.~1159]{Nikolaev1996}, in the absence of periodic orbits
each regular orbit in a nonsingleton limit set has equilibria as
its two limits. This part of the theorem also follows from the
transversal argument. By Jordan separation successive crossings
of a short transverse segment by a nonperiodic trajectory are
strictly ordered. A limit set therefore meets the interior of a
sufficiently short such segment in at most one point, by the flow
box theorem. An orbit contained in the limit set cannot accumulate
on a regular point at either end, since that would give infinitely
many distinct intersections in such a segment. Connectedness then
gives a single equilibrium at each end.

Suppose an $\omega$-limit set is not a singleton. It contains a
regular point by connectedness, hence a connection $p\to q$ with
$p\ne q$. The generating trajectory visits points arbitrarily
close to $q$ and later leaves a fixed small closed disk about $q$
excluding $p$. As in \cref{lem:first-backward}, a limit of the
first exit points has its entire negative semiorbit in the disk.
It belongs to the same $\omega$-limit set. Its backward limit must
be $q$, and its forward limit gives a homoclinic at $q$ or a
connection $q\to p$. Both were excluded. Time reversal excludes
nonsingleton $\alpha$-limit sets. Hence all regular trajectories
connect the poles and the direction is the same for all of them.

If the terminal pole were unstable, \cref{lem:first-backward}
would give a whole backward semiorbit trapped in a small closed
disk about it through a boundary point. This contradicts
convergence to the opposite pole in negative time.
\end{proof}

\begin{proof}[Proof of \cref{thm:polynomial}]
On the no-periodic-orbit promise reject inputs outside $\mathcal C$.
For a remaining input \cref{lem:poles} shows that either $F$ or
$-F$ is GAS. The characteristic tests alone do not choose the
direction. For example $F(z)=z+Jz$ passes both but is repelling.
With $\Phi$ the flow of \eqref{eq:spherical}, search in parallel
over positive rational $T$ for the two inclusions
\begin{equation}\label{eq:orientation}
 \Phi_T(\overline B_1)\subset B_1,\qquad
 \Phi_{-T}(\overline B_1)\subset B_1 .
\end{equation}
Each search uses the compact tests of \cref{sec:tests}. If $F$
is GAS the first succeeds by uniform attraction. The second
cannot succeed, even without the no-periodic-orbit promise.
Otherwise the negative iterates of a nonzero point of $B_1$
would all lie in $\overline B_1$, contradicting uniform forward
attraction there. The argument with reversed signs covers the
other orientation. This proves part~(1).

A periodic orbit rules out both orientations, proving
\eqref{eq:equivalence}. To decide GAS using a periodic-orbit
oracle on $\mathcal C$, first reject outside the class. Inside,
reject if a periodic orbit exists and otherwise run part~(1).
Conversely two unrestricted GAS queries decide periodic-orbit
existence on $\mathcal C$ by \eqref{eq:equivalence}. Finally
take as c.e.\ rejections the inputs outside $\mathcal C$ and
the inputs in $\mathcal C$ for which the backward search succeeds.
Every negative instance missed by these rejections has a periodic
orbit, which proves part~(3).
\end{proof}

\begin{corollary}\label[corollary]{cor:certificates}
On the promise that any field admitting a periodic orbit has at
least one with a sign-changing return displacement, polynomial
GAS is co-c.e. This includes fields all of whose periodic orbits
are hyperbolic.
\end{corollary}
\begin{proof}
Supplement the rejections in \cref{thm:polynomial} by a search for a
transverse return with opposite strict displacements at two endpoints.
Enumerate rational sections, parameter intervals and times
$0<t_1<t_2$. Check that all trajectories from the interval lie on
opposite sides of the section line at these two times, with the
normal velocity of one strict sign throughout the time window.
The crossing depends continuously on the starting point. Check
strictly opposite displacements at the endpoints, each measured
along the line. Compact flow enclosures certify these strict tests.
A zero displacement gives a periodic orbit. Conversely a short
section near a sign-changing cycle gives such data, by transversality
and continuous dependence. A rational line sufficiently close to a
chosen section also works since the local return maps are conjugate
by following the flow.
\end{proof}

The forward search in \eqref{eq:orientation} alone does not certify
GAS on an arbitrary field. A periodic orbit could lie strictly
inside the test disk. A cycle at which the displacement has a
strict local maximum of zero also evades the sign-change test.

\begin{proposition}\label[proposition]{prop:annulus}
For $F\in\mathcal C$, either every regular trajectory is periodic
or there are only finitely many periodic orbits, all isolated.
The first alternative holds exactly when zero is a center.
\end{proposition}

\begin{proof}
Work on the sphere and let $U$ be the interior of the union of
periodic orbits. A periodic orbit accumulated by other periodic
orbits lies in $U$. Indeed take a short transverse segment through
a point of accumulation and the analytic return near one period.
Each nearby periodic trajectory crosses the segment at most once
per circuit, by Jordan separation and the common crossing
orientation. Its intersection is therefore a fixed point of the
return. Accumulation forces the return to be the identity, producing
a whole neighborhood of periodic trajectories. In particular the
invariant boundary $\partial U$ contains no periodic orbit.

Suppose $U$ is nonempty. If $\partial U$ has a regular point, the
limit-set argument in \cref{lem:poles} applied to its orbit shows
that it joins the two poles. Indeed its limit sets lie in the closed
invariant boundary and so are free of periodic orbits. The exclusions
of homoclinics and opposite connections used only \eqref{eq:class}.
But every periodic orbit separates the poles by the planar index
theorem. A connection would meet such an orbit, which is impossible.
Thus $U$ fills the connected twice-punctured sphere. The origin is
a center in this case. For example it cannot have a characteristic
trajectory, and every sufficiently short return in
\cref{lem:return-interval} is fixed by the same crossing argument.
Conversely a center gives nonempty $U$. If $U$ is empty all
periodic orbits are isolated, and polynomial finiteness
\cite[Theorem~A]{Gerko2026} applies.
\end{proof}

Thus, after the c.e.\ rejections in \cref{thm:polynomial,cor:certificates},
a negative instance must have either a global center or a nonempty
finite collection of limit cycles all of which are semistable.
The global center case is co-c.e.\ on $\mathcal C$ by
\cref{thm:characteristic,cor:center-semi}.

\begin{remark}\label[remark]{rem:sphere}
The proof of \cref{lem:poles} used analyticity only near the two
poles. Thus the same orientation decision works for an effective
smooth flow on the sphere with two prescribed equilibria, no
periodic orbits, and analytic germs with effective exact algebraic
jets at both poles. By \cref{thm:inversion}, the entire escape
field after the change of speed used there extends to the sphere
with a flat germ at $N$. Its expression at $N$ is the negative
of the inverted field. It has no periodic orbits and a hyperbolic
sink at $O$. Already in this family, with the germ at $N$ in every
Gevrey class of order greater than one, deciding whether all regular
orbits tend to $O$ is $\Pi^0_2$-complete.
\end{remark}

\section{Hyperbolic periodic orbits, foci and boundedness}\label{sec:cycles}

At the double zeros in \cref{thm:smooth,thm:one-circle} the return
displacement touches zero without changing sign. A hyperbolic
periodic orbit has a return derivative different from one. Its
displacement changes sign, which one can detect by finite
computations. We investigate the effect both on global stability
when forward orbits are bounded and on local stability when
periodic orbits may accumulate at zero.

The lower bounds in this section prescribing hyperbolic
circles and the damped oscillator in \cref{prop:oscillator}
use \cref{lem:crossings} in
\cref{app:crossings}. That lemma uses single-fold Diophantine
representation. The preceding classifications and the results in
the absence of periodic orbits do not depend on it.

\subsection{Bounded orbits and a known sink}

\begin{theorem}\label{thm:bounded}
Consider effective planar fields with a unique equilibrium at zero,
a hyperbolic sink, all forward orbits bounded and all periodic
orbits hyperbolic. GAS is co-c.e.-complete. The lower bound holds
for entire formulas with integer arithmetic, sine, exponential and
a fixed rational normalization, unit angular speed, linear part
$J-I$, complete flow and either zero or two periodic orbits.
\end{theorem}

\begin{proof}
If there are no periodic orbits, every forward limit set contains
zero by boundedness and Poincar\'e--Bendixson. Since zero is a sink,
all solutions converge to it. A periodic orbit can be found by the
strict tests in \cref{cor:certificates}. This gives semidecision of
failure without requiring a bound on the orbits.

Use $K_e$ and $m$ from \cref{lem:crossings}. For $s=|z|^2$ put
\begin{equation}\label{eq:circles}
 \dot z=Jz-\frac{\exp(-s)}{35+16m}\big(K_e(s)-1\big)z .
\end{equation}
The field has bounded first derivatives on the real plane and
hence complete flow. The radial equation is autonomous, so every
periodic orbit is a circle. Each positive root $s_*$ of $K_e-1$
gives one, and the radial derivative there is
$-2s_*\exp(-s_*)K_e'(s_*)/(35+16m)\ne0$.
There are exactly $2|W_e|$ circles. With finitely many the drift
is inward beyond the last one. With infinitely many every initial
point is surrounded by an invariant circle, since their radii
are unbounded. Thus all forward orbits are bounded in either case.
GAS is equivalent to $W_e=\varnothing$. For the zero-or-two
promise enumerate just the first halting time of a given
computation if it halts, and nothing otherwise.
\end{proof}

The zero-or-two alternative is sharp for angular speed one.
The return $P$ on a ray is increasing. Its displacement is
negative near the sink, by local convergence and monotonicity.
A lone hyperbolic circle or other periodic orbit would give
$P(r)>r$ beyond its intersection with the ray. These iterates
could have no finite limit, contrary to boundedness. A return
after several turns cannot give any further periodic orbits,
since an increasing map has no higher periods.

In this angular class, having at least $k$ periodic orbits is c.e.\
for each positive integer $k$, by searching for $k$ disjoint
rational intervals with opposite strict signs at their endpoints.
Thus finiteness is $\Sigma^0_2$-complete and infinitude
$\Pi^0_2$-complete by \eqref{eq:circles} and \eqref{eq:complete}.
If one is given a closed disk in the basin about zero and a larger
disk containing every periodic orbit, absence of a fixed point
on the intervening compact interval is c.e.\ by uniform
approximation. This decides GAS under these additional data.
In the zero-or-two reduction $\overline B_1$ is always in the basin,
so no algorithm can supply the missing outer radius.

\subsection{Small hyperbolic orbits}

Write $D_2(\Sigma^0_2)$ for the differences of two $\Sigma^0_2$
sets, equivalently the intersections of a $\Sigma^0_2$ and a
$\Pi^0_2$ set. This class contains both classes and is contained
in $\Delta^0_3$.

\begin{theorem}\label{thm:hyperbolic}
Suppose zero is an isolated equilibrium of an effective smooth
planar field. Assume every periodic orbit contained in a sufficiently
small neighborhood of zero is hyperbolic. The neighborhood and
an isolating radius need not be given.
\begin{enumerate}
\item LS is $\Pi^0_2$-complete and LAS is $D_2(\Sigma^0_2)$-complete.
\item If instead some neighborhood contains no periodic orbit,
LS and LAS coincide and are $\Pi^0_2$-complete.
\item Under the hyperbolicity assumption, for fields of the form
$\dot z=Jz+b(z)z$, LS is $\Pi^0_2$-complete and LAS is
$\Sigma^0_2$-complete.
\end{enumerate}
All the lower bounds use complete fields given off zero by finite
expressions in rational operations, sine and exponential.
\end{theorem}

\begin{proof}
For rational $r>0$ let $E(r)$ mean that each point of $\partial B_r$
reaches norm strictly greater than $2r$ at some negative time,
possibly depending on the point. By strictness, rational times
and a finite cover suffice, so $E(r)$ is c.e. Consider
\[
 \mathcal P:\quad
 \forall n\ge1\ \exists r\in\Q,\quad 0<r<1/n,\quad E(r).
\]
Instability rules out $E(r)$ at every sufficiently small radius
by \cref{lem:first-backward}. Conversely LAS implies $\mathcal P$.
A nonzero point whose whole negative semiorbit stayed inside a
sufficiently small closed attracting disk would contradict uniform
forward attraction on that disk. A solution remaining there cannot
cease to exist at a finite negative time.

Let $\mathcal H$ mean that arbitrarily small open disks about zero
contain a hyperbolic periodic orbit surrounding zero. This is a
$\Pi^0_2$ test. In a prescribed punctured disk, use the transverse
interval and return window of \cref{cor:certificates}. Also check
that the flow segments stay in the disk, that the derivative of
the return stays strictly above or strictly below one, and that
the paths closed by the short section segments have nonzero
winding about zero. The derivative follows by the variational
equation and implicit differentiation at the transverse crossing.
Polygonal approximations with certified error smaller than the
distance to zero compute the winding, constant on the interval.
All tests hold on a sufficiently short section around a desired
orbit. Conversely a fixed point so obtained belongs to a hyperbolic
enclosing orbit even if the observed return makes multiple turns,
since its multiplier is a positive integral power of the one-turn
multiplier.

Stability without local attraction gives arbitrarily small
periodic orbits. Indeed, choose a disk containing no equilibrium
other than zero. By stability we may start as close as necessary
to keep the forward orbit in a smaller closed disk, yet choose
a point not converging to zero. Its limit set misses zero by
stability. Poincar\'e--Bendixson gives a periodic orbit, necessarily
surrounding zero by the index theorem. The disk can be arbitrarily
small. Conversely arbitrarily small enclosing orbits give stability
by trapping and preclude attraction. The promise now yields
\[
 \LS\iff\mathcal P\lor\mathcal H,\qquad
 \LAS\iff\mathcal P\land\neg\mathcal H .
\]
This proves the upper bounds in (1) and (2). The lower bounds for
LS and for (2) follow from \cref{thm:inversion}. For LAS in (1)
we combine the two obstructions in \cref{app:combination}.

For (3) the one-turn map is defined for all sufficiently small
positive radii by finite-time continuity at zero. The proof of
\eqref{eq:return-ls} and \eqref{eq:return-las} applies. Hyperbolicity
makes every sufficiently small fixed point a sign change.
Consequently LS amounts to arbitrarily small strict inward
returns, and LAS to the absence of arbitrarily small strict
outward returns. The strict signs can be found at rational radii,
giving the claimed upper bounds. For sharpness put $T=1/|z|^2$
and take
\[
 \dot z=Jz\pm\exp(-T)\big(K_e(T)-1\big)z .
\]
The perturbation extends effectively and flatly by zero, by the
polynomial derivative estimates in \cref{lem:crossings}. Linear
growth gives completeness. All periodic orbits are hyperbolic
circles. Infinitely many give stability without attraction. With
finitely many, the plus sign gives repulsion near zero and the
minus sign gives attraction. This proves the two reductions from
infinitude and finiteness.
\end{proof}

\subsection{A focus with a prescribed Taylor series}

For an analytic field with linear part $J$, a promise that zero
is a focus makes the search for a nonzero focal quantity terminate.
Here a focus means that nearby trajectories wind around zero and
that one-turn displacements on a sufficiently short punctured ray
are either all strictly inward or all strictly outward.

\begin{proposition}\label[proposition]{prop:smooth-focus}
For effective smooth fields $\dot z=Jz+b(z)z$ with a focus at
zero, deciding whether the focus attracts is limit computable.
Every limit-computable set reduces to this promise problem.
One elementary formula off zero suffices for all the reductions,
with Taylor series $Jz$, complete flow and only finitely many
periodic orbits on the promised instances.
\end{proposition}

\begin{proof}
For the upper bound approximate the displacements at radii $1/j$
in parallel, using the largest index with a certified strict sign,
as in \cref{thm:local}. All sufficiently large indices give the
same strict sign.

Conversely, take a program with a convergent stream of binary
predictions. Record an event at stage one and at each subsequent
stage $j$ at which the bit changes. We construct two functions
$R_0,R_1$ on $\R$, each bounded above by one, with all derivatives
of polynomial growth. If the final bit is $i$, there will be
$0\le u<a<1$ such that $R_{1-i}\le u$ everywhere and $R_i>a$
on some bounded interval of positive length.

Use a universal program index as the parameter, encoding both a
predictor and its input. For each bit represent the c.e.\ relation
that an event with this
bit occurs at stage $j$ by an integer polynomial, with the program
index as parameter. Write $j$ as a sum of four integer squares.
As in \cref{lem:score} homogenize in the integer witness coordinates
with a variable $v$ for $\pi$, writing $P(v,w)$ for the resulting
polynomial. Set $S=\sum_{\ell=1}^4 w_\ell^2$ for the coordinates
representing $j$. With an additional real variable $q$ use
\[
 H=B^2\left(P^2+\sin^2 v+\sum_\ell\sin^2 w_\ell+
             \big((v-3)(4-v)-q^2\big)^2\right).
\]
Use $B=16(1+M)$ with $M$ a polynomial bound on
$\|\nabla P\|_1+\|\nabla S\|_1$ on the unit box about $(v,w)$.
At $H\le1$, the last residual puts $v$ between $2$ and $5$, and
rounding $v,w$ to multiples of $\pi$ moves each coordinate by at
most $2/B$. Hence $v$ rounds to $\pi$, the rounded polynomial
vanishes by integrality after division by the power of $\pi$, and
$|S-\pi^2 j|\le1/4$ for an actual event. Conversely each event
gives $H=0$ by taking the exact multiples and
$q^2=(\pi-3)(4-\pi)$.

Evaluate $S/(1+S)-H$ for each bit along the dense curve of
\cref{lem:score}, including its own coordinate for $q$, to get
$R_0,R_1$. These have the stated derivative bounds. If the last
event is at $m$ with bit $i$, take $d=\pi^2(m-1)+1/4$ and
$u=d/(1+d)$. Then $R_{1-i}\le u$, since $H>1$ gives a negative
score. The score at the exact last witness is
$\pi^2m/(1+\pi^2m)>u$. Approximation and continuity give the
desired interval for $R_i$.

For $T=|z|^{-2}$, $s=T\cos(2\theta)=T^2(x^2-y^2)$ put
\[
 b(z)=\exp\big(T(R_0(s)-4)\big)-\exp\big(T(R_1(s)-4)\big).
\]
The bound $|b|\le2\exp(-3T)$ gives complete flow. Each derivative
near zero satisfies the same exponential estimate times a
polynomial in $T$, so extension by zero is effective and flat.

First integrate $b$ over one turn with $T$ fixed and large.
The set of angles for which $s$ lies in the selected interval has
length at least $c/T$, since $|ds/d\theta|\le 2T$ and the image
covers the interval. The term indexed by $i$ contributes at least
$(c/T)\exp(-(4-a)T)$ in magnitude. The other contributes at most
$2\pi\exp(-(4-u)T)$. Along the actual orbit $U=|z|^{-2}$ satisfies
$dU/d\theta=-2Ub$ with $U(0)=T$. Up to a first exit from
$[T-1,T+1]$ on one turn we have $|U-T|\le C T\exp(-3T)<1$,
excluding exit. The partial derivative of $b$ in $T$ at fixed
angle is bounded by a polynomial times $\exp(-3T)$. The error
in the integral is thus at most a polynomial times $\exp(-6T)$.
Consequently the actual log-radius change is negative for final
bit one and positive for final bit zero.

The equation for $U$ is real analytic even at $U=0$ for each
angle. Its return displacement is analytic on $[0,\infty)$ and
nonzero for all sufficiently large $U$. Thus it has only finitely
many positive zeros. This proves the claim, using only ordinary
Diophantine representation.
\end{proof}

\subsection{A damped oscillator with strictly negative divergence}

The same arithmetic lemma gives a different comparison with
\cref{thm:polynomial}. Here periodic orbits are excluded by a
pointwise inequality. The question is whether the work against a
strictly restoring force grows without bound.

\begin{proposition}\label[proposition]{prop:oscillator}
GAS is $\Pi^0_2$-complete for a fixed family of entire equations
\[
 \ddot x+\exp(-x^2)\dot x+a_e(x)=0
\]
with $x a_e(x)>0$ for $x\ne0$, $a_e'(0)=1$, complete flow
and divergence $-\exp(-x^2)$. The formulas use only integer
arithmetic, sine and exponential. Any prescribed finite order
of the Taylor expansion can be made common to all instances.
\end{proposition}

\begin{proof}
Put $q_e(x)=x(K_e(x^2)-1)$ and choose a fixed $d$ such that
$|q_e'(x)|\le C_e(1+|x|)^d$ by \cref{lem:crossings}.
For any sufficiently large integer $N>d$ take
\[
 a_e(x)=x\exp(-x^2)+x^{2N+1}\exp(-q_e(x)^2).
\]
The second term starts in degree $2N+1$. With $y=\dot x$ write
\[
 V_e(x)=\int_0^x a_e(t)\,dt,\qquad E=V_e(x)+y^2/2 .
\]
The potential is even and strictly increasing for $x>0$.
Since $\dot E=-\exp(-x^2)y^2$ and $|\dot E|\le2E$, the velocity
and hence the position stay bounded on each bounded time interval
in both directions. This proves completeness. Every bounded forward
orbit converges to zero, since its limit set must lie in $y=0$
and the only invariant subset there is the origin.

If $W_e$ is infinite, $q_e$ has arbitrarily large positive zeros
$R$. On $[R,R+c_e R^{-d}]$ we have $|q_e|\le1$ for some fixed
$c_e>0$. This interval alone contributes at least
$c_e\exp(-1)R^{2N+1-d}$ to $V_e$. Thus $V_e$ is proper and
all forward orbits are bounded. The origin is a hyperbolic sink.
If $W_e$ is finite, eventually $|q_e(x)|\ge x$, so
$U=\sup V_e<\infty$. Start at $x=0$ with
$y>1+U+\int_0^\infty\exp(-t^2)\,dt$. While $y\ge1$,
\[
 \frac{dy}{dx}=-\frac{a_e(x)}y-\exp(-x^2)
                    \ge-a_e(x)-\exp(-x^2).
\]
Integration excludes a first drop to one. Hence $x$ escapes.
This proves the reduction from infinitude, and \cref{thm:upper}
gives the converse bound.
\end{proof}

With the same damping and any polynomial restoring force satisfying
the sign condition, the potential is proper and the energy argument
always gives GAS.

\section{Open problems}\label{sec:discussion}

\subsection{Can one decide GAS for rational polynomial fields in the plane?}

This is the main open question. It includes the unrestricted cubic
case. By \cref{thm:polynomial} one can equivalently ask for a
periodic-orbit test on the decidable class $\mathcal C$. Here
the distinction between periodic orbits and the limit cycles
counted in Hilbert's sixteenth problem matters. The fields
$\dot z=Jz$ and $\dot z=Jz-z$ both belong to $\mathcal C$ and
both have zero limit cycles. The first has a global center and
the second is GAS. Once a center is excluded, \cref{prop:annulus}
shows that every periodic orbit in this class is a limit cycle.
Even a sharp degree bound leaves the question of how to detect
a zero of the return displacement that does not change sign.

A concrete special case already presents this difficulty. Take
\begin{equation}\label{eq:focused}
 \dot z=Jz+p(x,y)z,\qquad p\in\Q[x,y],\quad p(0)=-1,\quad
 p(z)<0\quad (|z|\ge R),
\end{equation}
with rational $R>0$ supplied. The exterior drift forces entry into
$\overline B_R$, by compactness on each closed annulus outside it.
Find rational $0<a<R$ with $p<0$ on $\overline B_a$. The time
$2\pi$ return $P$ on a ray is computable on $[a,R]$, and so is
\[
                   M=\max_{a\le r\le R}(P(r)-r).
\]
Both endpoint displacements are strictly negative. Thus $M<0$
is equivalent to GAS, and $M>0$ certifies a periodic orbit.
When $M=0$ the return is analytic with isolated fixed points and
inward displacement on both sides of each. To decide GAS it
would suffice to have sound certificates of failure covering
all these equality cases. Such certificates could also cover
some positive maxima.

For field degree at most three write
$p=-1+b(\theta)r+c(\theta)r^2$. The mean of $b$ is zero and
$c\le0$ by the exterior sign. On a periodic orbit $u=1/r$ would
satisfy $du/d\theta=u-b-c/u$. The integral of the right side
over a whole number of turns is strictly positive, a contradiction.
Hence GAS always holds. A cubic leading part of $p$ would change
sign, so the first possible field degree with a cycle in
\eqref{eq:focused} is five. Indeed $p=-(1-|z|^2)^2$ gives a
semistable unit circle. If $p$ depends polynomially on $|z|^2$
alone, counting positive roots settles the question in every
degree. Can one decide the general case of \eqref{eq:focused}?

\subsection{Can one decide the direction of the analytic return?}

For finite analytic inputs it remains to decide the two local
questions in the monodromic case. With linear part $J$ this
amounts to recognizing a center by \cref{prop:linear-center}.
At a degenerate singularity the return need only be analytic
on a punctured interval in our argument. Can one replace the
convergent predictions in \cref{thm:local} by a terminating
test for the eventual sign, including identity, for polynomial
fields of arbitrary degree? For finite Noetherian inputs?

\subsection{How much can a single punctured elementary formula express?}

The two smooth local lower bounds in \cref{thm:smooth} use a
cutoff. \Cref{cor:punctured} removes every nonanalytic point
other than zero by allowing one fixed additional entire function.
Do the same third-level bounds hold for expressions in rational
operations, sine and exponential required to be regular everywhere
off zero, with an effective smooth extension at zero? By
\cref{thm:hyperbolic}, at an isolated equilibrium such a
construction would have to allow nonhyperbolic periodic orbits
arbitrarily close to zero.

\paragraph{Use of AI.}
OpenAI Codex assisted in reviewing the literature, developing
the proofs and drafting the manuscript. Its contributions included
the constructions relating escape to instability, the local tests
at analytic singularities and the reduction of polynomial global
asymptotic stability to periodic-orbit existence. We also used
Codex to develop and check the Lean proofs.

\paragraph{Lean formalization.}
We formalized the main results in Lean~4, including the proof that
isolated periodic orbits cannot shrink to a monodromic equilibrium
of an analytic field (Appendix~\ref{app:passages}). The proofs
incorporate the single-fold representation theorem~\cite{SingleFold2026}
and Gerko's finiteness results~\cite{Gerko2026}. The
\href{https://github.com/j49liu/deciding-stability-in-the-plane/blob/2de451deea97ce641a7a49fcf8694a4bf4d680bb/THEOREMS.md}{theorem guide}
links each result to its Lean statement and explains where the proofs
differ. The sources and verification instructions are available at\\
\url{https://github.com/j49liu/deciding-stability-in-the-plane}
(commit \texttt{2de451d}).

\appendix
\section{Finiteness of isolated returns at an analytic singularity}
\label{app:passages}

The limit procedure in \cref{sec:returns} uses the following local
statement. We detail the analytic case because a polynomial degree
bound alone does not apply to an arbitrary analytic germ.

\begin{proposition}\label[proposition]{prop:analytic-passages}
Let zero be an isolated monodromic equilibrium of a real analytic
planar vector field. There is a neighborhood of zero containing no
whole isolated periodic orbit.
\end{proposition}

We use the finiteness theorem for systems of equations in
\cite[Theorem~13.1]{Gerko2026}. We specify this input separately
from the bound for polynomials in \cite[Theorem~A]{Gerko2026}.
The argument below does not require an effective upper bound, an
analytic extension of the return to zero, or a choice of the leading
term of an asymptotic expansion of that return. For the history of
the nonaccumulation problem see \cite[Section~1.1]{OpenAI2026Uniform}.

\subsection{The external finiteness result}

Here is the special case of \cite[Definitions~3.9 and~4.10,
Theorems~10.3 and~13.1]{Gerko2026} that we use. Start with real
variables and constants, arithmetic operations, the exponential, the
logarithm on positive arguments and functions analytic on neighborhoods
of compact boxes, evaluated in their interiors. Two additional
operations return the value at $t=1$ of a scalar solution on $[0,1]$
with prescribed small initial value. In the formulas below $f$ is
a fixed analytic germ at $(0,0)$ and
$\widetilde f(u,z)=f(u,z)-f(0,z)$. The two operations use the
following equations.
\begin{enumerate}
\item In the damped model \cite[Definition~4.2]{Gerko2026}, take
$L,W>0$ and
\begin{equation}\label{eq:damped-model}
 \frac{dz}{dt}=-Wz+L\widetilde f(u,z),\qquad
 u=c\exp(-L(1-t)).
\end{equation}
\item In the decreasing traversal of the additive model
\cite[Definition~4.4]{Gerko2026}, take $p_+>q>0$ and $|\delta|<1/2$.
Let $v_+>q$ solve
\[
 v_++\delta q\log(v_+/q)=p_+,\qquad U=\log(v_+/q).
\]
The left side increases strictly in $v_+$ for $v_+\ge q$.
For a fixed positive rational $\rho$, put
$v=q\exp(U(1-t))$ and use
\begin{equation}\label{eq:additive-model}
 \frac{dz}{dt}=-U(v+\delta q)z-U\widetilde f(u,z),\qquad
 u=c(v/q)^{-\rho}.
\end{equation}
\end{enumerate}
The operations have assigned domains
\cite[Definition~4.6 and Theorem~10.3]{Gerko2026}. For each fixed
model, the amplitude $c$ and initial value must lie in sufficiently
small open intervals about zero. In \eqref{eq:additive-model} one
also requires $q$ sufficiently large and $|\delta|$ sufficiently
small. These restrictions are independent of the unbounded lengths
$L$ and $U$.

With this assignment of domains, a finite system of equations built
by composition of the listed operations, with successive strict
inequalities specifying their domains, has only finitely many
isolated solutions when all variables are free. This is the
consequence of hereditary finiteness for the original system itself.
All data of our germ and all section locations will be constants.
The only free variables will be coordinates of section crossings.

\subsection{The exceptional boundary}

Use the adapted resolution in \cref{lem:effective-resolution}.
Here we need only its existence. Keep the incident sides of the
exceptional curves distinct. Equivalently, at the first blow-up take
the circle of oriented directions. Each further blow-up at a point
of this boundary replaces the point by the closed interval of
directions into the incident half-plane or quadrant. Locally the
charts are the corresponding sectors of the ordinary point blow-up.
Thus the resolved punctured neighborhood has one boundary circle
with finitely many corners. Orient the lifted field in each chart
by the sign on the interior sector as in \eqref{eq:lift-numerator}.
The orientations agree along overlapping regular edges, since
primitive representatives there differ by a unit of positive sign
on the interior.

A transverse regular boundary arc would give a characteristic
trajectory in one time direction. A regular corner requires a
transverse arc and is also excluded. At a singularity on a smooth
boundary the normal sign test in \cref{lem:departure}, applied in
both time directions, gives a characteristic trajectory. Consequently
every open edge is regular and invariant. At a corner the two
axes are invariant and at least one eigenvalue is nonzero. The
logarithmic rates on the two incident half-axes have strict signs
near the corner. Otherwise an axis would be identically singular
after division. The signs must be opposite, since equal signs
would give a characteristic trajectory by the corner test in
\cref{lem:departure}, possibly after reversal. There is therefore
one incoming edge and one outgoing edge at every corner.

The edges have a consistent cyclic orientation. At a regular point
of the first exceptional curve away from all later centers choose
a short transverse section projecting to a straight ray from zero.
A periodic orbit sufficiently close to zero must surround zero and
meet this section, by the index theorem. The section is crossed in
only one direction, so the orbit meets it once per period.

Use short transverse sections at the entrance and exit of each
corner. The transitions along compact regular edge segments between
these sections extend analytically across their boundary endpoints
by finite-time analytic dependence and transversality. If the
boundary has no corners, this already gives an analytic return at
zero and proves \cref{prop:analytic-passages}. We next show that
each corner transition is described by one of the two endpoint
equations, possibly with the input and output exchanged.

\subsection{A corner with two nonzero eigenvalues}

Choose the quadrant $x,y>0$ with incoming edge $x=0$ and outgoing
edge $y=0$. Divide the field by the positive logarithmic rate of
$x$ to obtain
\[
 \dot x=x,\qquad \dot y=-a(x,y)y,\qquad a(0,0)=\lambda>0 .
\]
The analytic change
\[
 z=y\exp\left(\int_0^y\frac{\lambda/a(0,s)-1}{s}\,ds\right)
\]
has derivative one at zero, since the integrand has a removable
singularity. It gives $\dot z=f(x,z)$ with $f(0,z)=-\lambda z$.
Take the entering point $(\xi,b)$ in $(x,z)$ coordinates and the
exit section $x=c$, with $0<\xi<c$. In time normalized to $[0,1]$
the equation is \eqref{eq:damped-model} with
\[
 L=\log(c/\xi),\qquad W=\lambda L,\qquad u=x,\qquad z(0)=b .
\]
The germ $f$ is fixed before choosing $b,c>0$, which can thus be
chosen within the assigned bounds. In a sufficiently small box,
$z$ decreases at logarithmic rate at least $\lambda/2$ in the
original unnormalized clock. The orbit stays in the box through
exit and its exit height tends to zero as $\xi\downarrow0$.

\subsection{A corner with a zero eigenvalue}

After a possible reversal of time and interchange of coordinates,
choose the positive quadrant with the strong direction attracting.
Divide by the negative of its logarithmic rate. The equations become
\begin{equation}\label{eq:weak-corner}
 \dot y=-y,\qquad \dot x=x f(x,y),\qquad
 f(x,0)=a x^k+O(x^{k+1}),\quad a>0,\quad k\ge1 .
\end{equation}
We first make the dependence of $f$ on $y$ vanish to sufficiently
high order in $x$. Write $f_j(y)$ for the coefficient of $x^j$
in the current $f$. For $j=0,\ldots,2k$ successively replace $x$ by
\[
 x\exp\big(x^j b_j(y)\big),\qquad
 y b_j'(y)=f_j(y)-f_j(0),\qquad b_j(0)=0 .
\]
Each $b_j$ is analytic and each change fixes the edge $y=0$
pointwise. Before reexpressing the field in the new coordinate,
the change in logarithmic velocity is
\[
 x^j\big(j b_j(y) f(x,y)-y b_j'(y)\big).
\]
The step $j=0$ removes the entire coefficient of $x^0$, since
$f(0,0)=0$. Thereafter $f=O(x)$, and the $j$th step for $j\ge1$
changes the coefficient of $x^j$ to $f_j(0)$, preserving lower ones.
Reexpression in the new coordinate affects only terms of order at
least $j+1$ at these steps. Dropping the new coordinate names gives
\[
 f(x,y)=g(x)+x^{2k+1}R(x,y),\qquad g(x)=f(x,0).
\]

For $x>0$, an antiderivative of $-1/(xg(x))$ is
$x^{-k}A(x)+b\log x$, where $A$ is analytic with $A(0)=1/(ka)$.
Put $\gamma=-b/k$. By the analytic implicit function theorem
there is a positive analytic $h$ solving
\[
 h(x)+\gamma x^k\log h(x)=A(x),\qquad h(0)=A(0).
\]
Set $X=xh(x)^{-1/k}$ and $v=X^{-k}$. The antiderivative now equals
$v+\gamma\log v$. Differentiating it along \eqref{eq:weak-corner}
gives
\[
 \frac{d\log y}{d\log v}
    =(v+\gamma)\frac{g(x)}{f(x,y)}
    =v+\gamma+X R_1(X,y)
\]
with $R_1$ analytic at zero. Indeed $g/f-1$ is divisible by
$x^{k+1}$ as an analytic germ, and $v$ has a pole of order $k$.

Enter at $X=\xi$, $y=b_0>0$ and leave at $v=q$, or
$X=q^{-1/k}$. Take $0<\xi<q^{-1/k}$. For the normalized time put
\[
 v_+=\xi^{-k},\qquad U=\log(v_+/q),\qquad v=q\exp(U(1-t)).
\]
The equation for $z=y$ has the form \eqref{eq:additive-model} with
\[
 \delta=\gamma/q,\quad p_+=v_++\gamma\log(v_+/q),\quad
 \rho=1/k,\quad c=q^{-1/k},\quad u=X ,
\]
and with kernel $(u,z)\mapsto u R_1(u,z)z$, whose value at $u=0$
is zero. The kernel is fixed before the sections are chosen.
Increasing $q$ makes $|\delta|$ and $c$ arbitrarily small, while
$p_+>q$ holds for all $v_+>q$ once $q>2|\gamma|$. Choose $b_0$
within the assigned initial interval. Near the corner $x$ increases
and $y$ decreases. The time to reach the fixed exit tends to infinity
as $\xi\downarrow0$, since the logarithmic rate of $x$ is bounded.
Hence the exit height tends to zero.

If we reversed the local field, write the same graph equation
with the entering and exiting section parameters exchanged.
The transition is strictly increasing on small positive parameters
by uniqueness and the ordering of section points, and tends to zero
at the endpoint. Its inverse is therefore defined on a positive
interval with endpoint zero and also tends to zero.

\subsection{Closing a circuit}

\begin{proof}[Proof of \cref{prop:analytic-passages}]
The passages just constructed map sufficiently small positive
entering parameters to positive exiting parameters tending to zero.
The finite sequence of corner boxes and regular flow boxes therefore
carries every sufficiently small start on the chosen ray once around
the boundary and back to the ray. The boxes can be taken disjoint
from that section except at the departure and return. All matching
coordinates on the regular sections may be chosen analytic with
nonzero derivative at the edge. The transition functions on those
sections are restricted to small intervals inside their boxes of
analyticity.

Introduce one positive unknown per section, including the initial
ray. Equate the coordinate on each next section to the endpoint of
the corresponding transition, using the initial coordinate again
at the end. For reversed passages use the exchanged graph equation.
All domain tests are strict. In particular the clocks of the two
corner models are expressions in the section coordinates and fixed
constants. Thus the external finiteness result applies to these
equations with all unknowns free.

Each isolated periodic orbit sufficiently close to zero gives an
isolated solution. Indeed its crossing with the ray determines all
successive coordinates uniquely. Nearby solutions would give nearby
periodic orbits by continuous dependence through the finitely many
transverse passages at positive arguments. Distinct orbits give
different solutions. If isolated cycles lay in arbitrarily small
neighborhoods of zero, their ray intersections would tend to zero
and give infinitely many distinct isolated solutions of this fixed
system. This contradicts \cite[Theorem~13.1]{Gerko2026}.
\end{proof}

\section{Two simple crossings per accepted input}\label{app:crossings}

The next lemma extends the one-witness argument in
\cite[Section~8]{LiuLine}. This is the only place we use the
polynomial single-fold representation theorem
\cite[Theorem~1.1]{SingleFold2026}.

\begin{lemma}\label[lemma]{lem:crossings}
There is a fixed entire expression $K_e(t)$ in integer arithmetic,
sine and exponential, polynomial in $e$, with $K_e(0)=36+16m$ for
a fixed $m$. Each real derivative has polynomial growth on the
real axis for fixed $e$. The real solutions of $K_e(t)=1$ consist
of exactly two simple roots for each $n\in W_e$, each larger than
$\max(3,n)$. If $W_e$ is finite then $K_e>2$ off a bounded interval.
If $W_e$ is empty then $K_e>2$ everywhere.
\end{lemma}

\begin{proof}
Apply single-fold representation to the c.e.\ relation $n\in W_e$.
Shifting natural number variables by one gives a polynomial
$p(e,k)$ with integer coefficients whose positive integer zeros
$k=(k_1,\ldots,k_m)$ for given $e$ are in bijection with $W_e$,
with $k_1=n+1$. Let $d\ge\max(1,\deg_k p)$ and expand
$P_e(z,y)=z^d p(e,y/z)$ as a polynomial. For $X=(t,z,y)$ put
\[
\begin{split}
 \phi(v)&=16\exp\big(1-\exp(100(m+1)v)\big),\\
 A(X)&=4(z-3)^2+4\Big(tz-(L+e)z^2-\sum_i y_i^2\Big)^2
             +4P_e(z,y)^2+\sum_i\phi(y_i).
\end{split}
\]
All derivatives of $\phi$ are bounded on the real line, and
$\phi(v)\ge16$ for $v\le0$. With $M=m+2$ set
\[
 s_0=t,\quad s_{j+1}=t^D\sin s_j,\quad
 X(t)=(s_0,\ldots,s_{M-1}),\quad u(t)=s_M,\quad
 K_e(t)=A(X(t))+u(t)^2 .
\]
These expressions have the stated value at zero and growth bounds.
The initial values of the exponential generators are algebraic.

Use the sup norm. For $v\ge1$ and $L,e\le 2v$, the Lipschitz
constant of $A$ on the box of radius $2v$ is at most $Bv^b$ for
fixed effective integers $B,b$. Choose an integer $D\ge b+5$, then
$L\ge100$ so large that for all $v\ge L$,
\[
 8v^{1-D}\le1/4,\qquad 8Bv^{b+1-D}\le1/4,\qquad
 D(v+1)^{D-1}\le v^D/8 .
\]

\emph{Rounding.}
At a point with $K_e(t)\le2$, one has $2\le z\le4$, $y_i>0$,
$|u|\le2$ and
\[
 t\ge (L+e)z-1/z\ge L+e,\qquad \sum_i y_i^2\le 4t+1 .
\]
Every coordinate of $X(t)$ is followed in the recursion by a
value of magnitude at most $t$. Hence it is within $2t^{1-D}$
of a multiple of $\pi$. Rounding gives $Y=(\pi a,\pi,\pi k)$
and changes $A$ by at most $1/4$. Since $A(Y)<3$, all $k_i$
are positive. The second and third squared residuals at $Y$
are squares of integer multiples of $\pi^2$ and $\pi^d$,
respectively. Both vanish, so $p(e,k)=0$ and
\[
 \pi a=T_k:=\pi\Big(L+e+\sum_i k_i^2\Big).
\]
At this tuple $A(Y)\le4(\pi-3)^2+m\phi(\pi)<1/4$. Thus throughout
$\{K_e\le2\}$ we have $A(X(t))\le1/2$ and $|t-T_k|\le1/4$.
The tuple is locally constant on this closed set. This proves
the location and tail assertions.

\emph{Reaching each tuple.}
Fix such a witness and write $Y=(\pi a_0,\ldots,\pi a_{M-1})$.
On $|t-T_k|\le1/2$ set $b_M=0$ and work backwards by
\[
 b_j(t)=\pi a_j+(-1)^{a_j}\arcsin\big(b_{j+1}(t)/t^D\big).
\]
Each target coordinate has magnitude at most $T_k$. Inductively
$|b_{j+1}|\le T_k+1$ gives $|b_j-\pi a_j|\le 8t^{1-D}$, since
$|\arcsin q|\le2|q|$ for $|q|\le1$. Hence $b_0$ maps this interval
into itself and has a fixed point. There $s_j=b_j$, $u=0$ and the
Lipschitz estimate gives $K_e\le1/2$. The component of
$\{K_e\le2\}$ containing this point is confined to
$|t-T_k|\le1/4$. Its two endpoints have value two, giving at
least two crossings for this tuple.

\emph{Separation.}
For any $v,w$ with $K_e\le2$ and the same rounded tuple put
$d_j=|s_j(v)-s_j(w)|$. For $j<M$ the two arguments lie within
$1/4$ of the same multiple of $\pi$, so the cosine between them
has constant sign and magnitude at least $1/2$. Thus
\[
 d_{j+1}\ge v^D d_j/2-|v^D-w^D|
       \ge v^D(d_j/2-d_0/8).
\]
Inductively $d_{j+1}\ge v^D d_j/8\ge d_j$. Consequently
\[
 |v-w|\le|u(v)-u(w)|,\qquad
 |A(X(v))-A(X(w))|\le\tfrac14 |u(v)-u(w)|.
\]
At a crossing $|u|\ge1/\sqrt2$. Factoring $u(v)^2-u(w)^2$ shows
that two crossings with the same tuple and the same sign of $u$
coincide. For $v$ a crossing and $w$ sufficiently close, the tuple
still agrees and $|u(v)+u(w)|\ge1/2$. The same factorization gives
$|K_e(v)-K_e(w)|\ge |v-w|/4$, proving simplicity.
\end{proof}

\section{Combining escape and small hyperbolic circles}\label{app:combination}

We prove the remaining lower bound of \cref{thm:hyperbolic}. The
set below is $D_2(\Sigma^0_2)$-complete by independent reductions
to totality and finiteness in \eqref{eq:complete}.
\[
 \{(e,f): W_e=\N\ \text{and } W_f\text{ is finite}\}.
\]
We use $e$ to control escape and $f$ to insert circles. Our main
concern is to avoid creating new periodic orbits between the
inserted circles.

For $z=(x,y)$ write $s=|z|^2$, $u=|x|$, $v=|y|$. Use $G_e$
from \eqref{eq:auxiliary} and $K_f$ from \cref{lem:crossings}.
Define
\begin{equation}\label{eq:combined}
\begin{aligned}
 h(s)&=K_f(s)-1,& a(s)&=(1+\exp(4s)h(s)^2)^{-1},\\
 B(z)&=(1-a)G_e(z)-az,& W(z)&=h B(z)+\exp(-8s)Jz .
\end{aligned}
\end{equation}
Set $X(z)=\exp(-s^2)W(z)$ and take its time-reversed inversion
$Y$ as in \eqref{eq:inversion-fields}, extended by zero at zero.
Every fixed derivative of $W$ has a bound of the form
$C(1+s)^d\exp(Cs)$ by the real derivative estimates for $K_f$
and the denominators bounded below by one. Thus $X$ is complete,
and $Y$ is smooth and flat at zero with effective derivative
bounds there. Indeed each fixed derivative after inversion
is bounded near zero by a polynomial in $1/|w|$ times
$\exp(-|w|^{-4}+C|w|^{-2})$.
At infinity $Y$ has at most linear growth since $W(z)=O(|z|)$
near zero. Both fields are analytic on the punctured plane.

\subsection*{Which periodic orbits occur?}

For $v\le1$ the quantity $A$ in \eqref{eq:auxiliary} is nonpositive,
since $2-2/(1+y^2)\le2y^2$ and $16\sin^2 y\ge 4y^2$.
Hence $z\cdot G_e\le-s/(1+s)$ there. Everywhere
$z\cdot G_e\le2s(1+s)|z|^2$. On any circle with
$0<|h|<\exp(-4s)$ we have $z\cdot B<0$. For $s\le1$ this follows
from the first estimate and for $s\ge1$ from
\[
 \frac{a}{1-a}=\frac{\exp(-4s)}{h^2}>\exp(4s)>2s(1+s).
\]
All crossings of such a circle have the same strict orientation,
so neither a periodic orbit nor an equilibrium can meet it.

At $h=0$ there is a circle with nonzero angular speed. Here $B=-z$,
so the derivative of the radial velocity for $W$ is
$-2s h'(s)\ne0$, independent of the angle. This proves hyperbolicity.
Every remaining candidate orbit lies where $|h|\ge\exp(-4s)$.
Divide $W$ by $h$ to obtain $B+\delta Jz$ with
$|\delta|\le\exp(-4s)$. For $v\ge1$ the component toward the
horizontal axis is at least
\[
 \frac1{1+s}-\sqrt{s}\exp(-4s)>0.
\]
For $v\le1$ the radius decreases strictly off zero. Thus a periodic
orbit would contradict the first estimate at its maximum $v$ or
the second over the whole period. These estimates also exclude
nonzero equilibria. Positive time changes, inversion and time
reversal preserve hyperbolicity. If $W_f$ is infinite, the
resulting circles accumulate at the origin of $Y$, precluding LAS.

\subsection*{The exterior dynamics when the number of circles is finite}

If $W_f$ is finite choose $R_0\ge2$ with $h\ge1$ for $s\ge R_0^2$.
In this exterior region divide $W$ by $h(1-a)>0$. This gives
\[
 G_e-\rho z+\epsilon Jz,\qquad
 \rho=\frac{\exp(-4s)}{h^2}\le\exp(-4s),\qquad
 \epsilon=\frac{\exp(-8s)(1+\rho)}h\le2\exp(-8s).
\]
Each component differs from that of $G_e$ by at most
$3\sqrt s\exp(-4s)<1/8$. We compute signs in this divided time,
using the complete field $X$ for continuation and compactness.

While $v\ge1$, the inequality
$2\sqrt s\exp(-8s)\le1/(2(1+s))$ gives
\[
 v'\le-v\sin^2v-\frac{v}{2(1+s)} .
\]
Once $v\le1$ it remains so while exterior and $s'\le-2s/(1+s)$
forces entry into $B_{R_0}$. A trajectory remaining exterior
therefore has $v\downarrow L\ge1$ and $u\to\infty$. Indeed, on
any compact part of this exterior with $v\ge1$, the speed for $X$
is bounded and the vertical descent rate is bounded away from zero.
Repeated visits would force unbounded descent by taking short
disjoint intervals of fixed length in a slightly larger compact set.

If $\sin L\ne0$ then eventually $A\le0$, so $u'\le-u+1/8<0$,
a contradiction. Otherwise $L=n\pi$ for a positive integer $n$.
For an accepted label, once $v$ is within the width $\eta$ in
\cref{lem:score}, choose one of the vertical barriers beyond the
current $u$. On that barrier $A<0$, so the same estimate on $u'$
prevents crossing. Thus if $W_e=\N$ every exterior orbit enters
$B_{R_0}$.

For any $L_0>R_0$ the forward images under $X$ of
$\overline B_{L_0}$ are now uniformly bounded. Cover its boundary
by finitely many neighborhoods with finite times witnessing entry
into $B_{R_0}$. Each excursion outside $\overline B_{L_0}$ starts
on the boundary and lasts at most the maximum of those times.
Finite-time compactness gives the bound. By \eqref{eq:inversion-flow}
this proves LS for $Y$, since sufficiently distant points cannot
enter $\overline B_{L_0}$ in backward time. There are no sufficiently
small periodic orbits of $Y$, so \cref{thm:hyperbolic}(2) gives LAS.

Finally suppose label $n$ is missing. For $R\ge\max(16,R_0)$ take
the closed strip
\[
 u\ge R,\qquad \frac1{8u}\le v-n\pi\le\frac1{4R}.
\]
Throughout it $H_e>1$. At $u=R$ we have
$A\ge3/10-(1+16/R^2)/16>1/5$, hence $u'>0$ even with the
perturbation. On the lower boundary
$A\ge3/10-(1+16/u^2)/64>1/4$, and
\[
 \left(v-n\pi-\frac1{8u}\right)'
 \ge-\frac{65v}{64u^2}
     +\frac{(1+v^2)(u^2/4-1)}{8u}
     -\frac{1+1/(8u^2)}8>0 .
\]
Indeed $(u^2/4-1)/(8u)\ge63/128$ and $65/(64u^2)<1/128$.
On the upper boundary $v'<0$. Positive invariance forces escape
by the vertical descent argument. Inversion thus gives an orbit
of $Y$ tending to zero in backward time, contradicting LS.
This proves exactly the required conjunction.

\bibliographystyle{abbrv}
\bibliography{refs}

@misc{Binyamini2015,
  author = {Binyamini, Gal and Novikov, Dmitry},
  title = {Multiplicities of {Noetherian} deformations},
  howpublished = {\href{https://arxiv.org/abs/1406.5959v2}{arXiv:1406.5959v2}},
  year = {2015}}

@article{Boreale2019,
  author = {Boreale, Michele},
  title = {Algebra, coalgebra, and minimization in polynomial differential equations},
  journal = {Log. Methods Comput. Sci.}, volume = {15}, number = {1},
  pages = {14:1--14:27}, year = {2019},
  doi = {10.23638/LMCS-15(1:14)2019}}

@article{Cano1998,
  author = {Cano, Felipe},
  title = {Reduction of the singularities of foliations and applications},
  journal = {Banach Center Publ.}, volume = {44},
  pages = {51--71}, year = {1998}, doi = {10.4064/-44-1-51-71}}

@article{Cardona2023,
  author = {Cardona, Robert and Miranda, Eva and Peralta-Salas, Daniel},
  title = {Computability and {Beltrami} fields in {Euclidean} space},
  journal = {J. Math. Pures Appl.}, volume = {169},
  pages = {50--81}, year = {2023},
  note = {\href{https://arxiv.org/abs/2111.03559v3}{arXiv:2111.03559v3}}}

@article{CollinsGraca2009,
  author = {Collins, Pieter and Gra{\c c}a, Daniel S.},
  title = {Effective computability of solutions of differential inclusions: The ten thousand monkeys approach},
  journal = {J. Universal Comput. Sci.},
  volume = {15}, number = {6}, pages = {1162--1185}, year = {2009}}

@book{DLA2006,
  author = {Dumortier, Freddy and Llibre, Jaume and Art{\'e}s, Joan C.},
  title = {Qualitative Theory of Planar Differential Systems},
  series = {Universitext}, publisher = {Springer}, address = {Berlin},
  year = {2006}, doi = {10.1007/978-3-540-32902-2}}

@article{Espin2018,
  author = {Esp{\'i}n Buend{\'i}a, Jos{\'e} Gin{\'e}s and Jim{\'e}nez L{\'o}pez, V{\'i}ctor},
  title = {A topological classification of plane polynomial systems having a globally attracting singular point},
  journal = {Electron. J. Qual. Theory Differ. Equ.},
  pages = {1--28}, year = {2018},
  note = {\href{https://doi.org/10.14232/ejqtde.2018.1.23}{Paper No.~23}},
  doi = {10.14232/ejqtde.2018.1.23}}

@misc{Garcia2026,
  author = {Garc{\'i}a, Isaac A. and Gin{\'e}, Jaume},
  title = {A new approach to the {Poincar{\'e}} center problem},
  howpublished = {\href{https://arxiv.org/abs/2603.09941v4}{arXiv:2603.09941v4}},
  year = {2026}}

@misc{Gerko2026,
  author = {Gerko, Alex},
  title = {Uniform finiteness of limit cycles of planar polynomial vector fields},
  howpublished = {\href{https://hexagonmath.org/2612.02523v1}{Hexagon 2612.02523v1}},
  year = {2026}}

@article{Graca2015,
  author = {Gra{\c c}a, Daniel S. and Zhong, Ning},
  title = {An analytic system with a computable hyperbolic sink whose basin of attraction is non-computable},
  journal = {Theory Comput. Syst.}, volume = {57}, number = {2},
  pages = {478--520}, year = {2015},
  note = {\href{https://arxiv.org/abs/1409.1163}{arXiv:1409.1163}}}

@article{GracaZhong2022,
  author = {Gra{\c c}a, Daniel S. and Zhong, Ning},
  title = {Computing the exact number of periodic orbits for planar flows},
  journal = {Trans. Amer. Math. Soc.}, volume = {375},
  pages = {5491--5538}, year = {2022}, doi = {10.1090/tran/8644},
  note = {\href{https://arxiv.org/abs/2101.07701v2}{arXiv:2101.07701v2}}}

@article{Hilbert1902,
  author = {Hilbert, David},
  title = {Mathematical problems},
  journal = {Bull. Amer. Math. Soc.}, volume = {8},
  pages = {437--479}, year = {1902},
  note = {Translated by Mary Winston Newson.
          \href{https://people.reed.edu/~davidp/341/resources/hilbert.pdf\#page=29}{Problem~16, p.~465}}}

@misc{Korda2026,
  author = {Korda, Milan},
  title = {{Lyapunov} stability of polynomial vector fields is undecidable},
  howpublished = {\href{https://arxiv.org/abs/2609.22058v2}{arXiv:2609.22058v2}},
  year = {2026}}

@misc{LiuHomogeneous,
  author = {Liu, Jun},
  title = {The complexity of deciding stability of planar homogeneous polynomial vector fields},
  howpublished = {\href{https://hexagonmath.org/2612.07046v1}{Hexagon 2612.07046v1}},
  year = {2026}}

@misc{LiuLine,
  author = {Liu, Jun},
  title = {Deciding stability on the real line},
  howpublished = {\href{https://hexagonmath.org/abs/2612.07814}{Hexagon 2612.07814v1}},
  year = {2026}}

@misc{LiuRates,
  author = {Liu, Jun},
  title = {Deciding global exponential stability and input-to-state stability on the real line},
  howpublished = {\href{https://hexagonmath.org/abs/2612.07905}{Hexagon 2612.07905v1}},
  year = {2026}}

@misc{Marks2024,
  author = {Marks, Andrew},
  title = {Computability theory},
  howpublished = {\href{https://math.berkeley.edu/~marks/notes/computability_notes_v1.pdf}{Lecture notes}, February 25},
  year = {2024}}

@article{Nikolaev1996,
  author = {Nikolaev, Igor},
  title = {The {Poincar{\'e}--Bendixson} theorem and arational foliations on the sphere},
  journal = {Ann. Inst. Fourier (Grenoble)}, volume = {46}, number = {4},
  pages = {1159--1181}, year = {1996}, doi = {10.5802/aif.1544}}

@misc{SingleFold2026,
  author = {{OpenAI}},
  title = {Single-fold {Diophantine} representations},
  howpublished = {Preprint, September 24}, year = {2026},
  note = {\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Single-fold-Diophantine-representations-September-24-2026/build/main.tex}{Electronic text},
          \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/SingleFold/Main.lean}{Lean proof}}}

@misc{OpenAI2026Uniform,
  author = {{OpenAI}},
  title = {Uniform bounds for planar polynomial limit cycles},
  howpublished = {\href{https://github.com/openai/math/tree/main/preprints/uniform-bounds-for-planar-polynomial-limit-cycles-September-24-2026}{Preprint}, September 24},
  year = {2026}}

@incollection{Poonen2014,
  author = {Poonen, Bjorn},
  title = {Undecidable problems: A sampler},
  editor = {Kennedy, Juliette},
  booktitle = {Interpreting {G\"odel}: Critical Essays},
  pages = {211--241}, publisher = {Cambridge University Press}, year = {2014},
  note = {Section references follow the \href{https://math.mit.edu/~poonen/papers/sampler.pdf}{author's version}}}

@misc{ShevchenkoLiuLiu2026,
  author = {Shevchenko, Ivan O. and Liu, Jun and Liu, Xinzhi},
  title = {Global asymptotic stability of homogeneous polynomial vector fields is undecidable},
  howpublished = {\href{https://arxiv.org/abs/2610.12434v2}{arXiv:2610.12434v2}},
  year = {2026}}

@incollection{Teissier1995,
  author = {Teissier, Bernard},
  title = {Introduction to curve singularities},
  booktitle = {Singularity Theory ({Trieste}, 1991)},
  pages = {866--893}, publisher = {World Scientific}, year = {1995},
  note = {\href{https://webusers.imj-prg.fr/~bernard.teissier/documents/Triestefinal.pdf}{Author's preprint}}}

@misc{Villanueva2026,
  author = {Villanueva, Yovani and Tucker, Warwick},
  title = {{Darboux}-type center conditions for families of planar polynomial vector fields},
  howpublished = {\href{https://arxiv.org/abs/2602.22558v2}{arXiv:2602.22558v2}},
  year = {2026}}
\end{document}